%% file: Blocks.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\ord}{v_p}
\newcommand{\CT}{\operatorname{CT}}

\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{30 December 2026}
\newcommand{\reviewtitle}{\maketitle\tableofcontents}
\tikzset{mid/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=5pt},
main/.style={mid,thick,fill=black!5},ext/.style={mid,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]}}}
\newcommand{\cL}{\mathcal L}

\newenvironment{main}{\begin{introtheorem}}{\end{introtheorem}}
\title[Uniform recurrences for diagonal blocks]{Weighted words, rational diagonals and\\ exact boundary terms at growing precision}
\begin{document}
\begin{abstract}
For every prime and every positive integer $k$ we construct a monic
$p$-adic polynomial giving a recurrence with error of valuation at least
$kh-O(1)$ at height $h$ for blocks of a rational diagonal. The same
polynomial works for every block offset and every integral polynomial
weight, with an explicit loss depending on the degree. A common
denominator on a space of rational functions gives the recurrence.
Removing factors invisible to the chosen observations gives the shortest
one at the prescribed rate. We also treat continuous weights of specified
regularity, mixed block heights with several interior lattice points,
and exact scalar descent in families with singular fibres.
For odd primes we construct the operator directly for balanced
rational Pochhammer ratios with bounded denominators at the
given prime, by a finite weighted graph.
The underlying operator bound extends to finite-memory weights on
arbitrary alphabets. We give both finite-precision tests and the
exact boundary identities needed before passing to a scalar.
\end{abstract}
\reviewtitle
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[t:main]{\ref*{t:main}~uniform recurrence}
$\cdot$ \hyperref[t:visible]{\ref*{t:visible}~visible factors}
$\cdot$ \hyperref[t:mixed]{\ref*{t:mixed}~interior points}
$\cdot$ \hyperref[thm:A]{\ref*{thm:A}~endpoints}
$\cdot$ \hyperref[thm:minimal7]{\ref*{thm:minimal7}~minimality}
$\cdot$ \hyperref[thm:direction8]{\ref*{thm:direction8}~directions}
$\cdot$ \hyperref[thm:polytope8]{\ref*{thm:polytope8}~uniform precision}
$\cdot$ \hyperref[thm:mixed8]{\ref*{thm:mixed8}~mixed heights}.\par\endgroup\medskip

\section{Introduction and main results}
A prime dilation groups a long sum into short blocks. There are
two ways to retain what is needed at the next height. One can
construct a state from the digits, or use a division of the
weights as in \cite{CompIII} to retain a remainder and a
primitive. The first construction begins here, and the second
begins in Section~\ref{sec:intro}. \cite[\S12]{CompV} asks
what a row can see after either construction. The coordinate
kept by the regulator comparison in \cite{CompReg} is the value of the primitive
at zero. Section~\ref{sec:block} explains why retaining that
coordinate matters even before a CM point is specified.

For a prime $p$ write $v(p)=1$, $v(0)=+\infty$. Let $x=(x_1,\ldots,x_b)$,
$b\ge1$, and let $P,Q\in\Z_p[x]$ with $Q(0)=1$. Choose positive integers
$D_i\ge\max(\deg_{x_i}P,\deg_{x_i}Q)$. With $\mathbf1=(1,\ldots,1)$ put
\[
 a_j=[x^{j\mathbf1}]P/Q,\qquad
 B_h(g;q)=\sum_{j=qp^h}^{(q+1)p^h-1}g(j)a_j,\qquad h,q\ge0 .
\]
The forward shift $E$ increases $h$ at fixed $q$. A recurrence at rate
$k$ means a polynomial $A$ such that $v((A(E)B)_h)\ge kh-C$ for
one $C$ independent of $h,q$. The limit $h\to\infty$ is taken at fixed $p$.
A recurrence at fixed precision alone gives no such rate.

For $m\ge1$ repeat $w(m)=m-\lceil m/p\rceil$ exactly
$\prod_i(mD_i+1)$ times in a nondecreasing list $w_1,w_2,\dots$.
Set $S_n=\sum_{i=1}^nw_i$, $S_0=0$, and
\[
 C_k=\max_{n\ge0}(kn-S_n),\qquad
 N_k=\max\{n:S_n\le kn\}.
\]
Both are finite because the weights tend to infinity.
\begin{introtheorem}[Uniform block recurrence]\label{t:main}
For each $k\ge1$ there is a monic $A_k\in\Z_p[Z]$ of degree
$s\le N_k$, depending only on $p,Q,(D_i),k$. For every allowed numerator,
every $h,q\ge0$ and every $g\in\Z_p[X]$ of degree at most $l$,
\[
 v((A_k(E)B)_h(g;q))\ \ge\ k(h+s)-C_k-l .
\]
If $g:\Z_p\to\Z_p$ satisfies $v(g(x)-g(y))\ge k v(x-y)$
for distinct $x,y$, then instead one has
\[
 v((A_k(E)B)_h(g;q))\ \ge\ k(h+s)-C_k-k .
\]
\end{introtheorem}
The proof in Section~\ref{s:rec} includes the case $A_k=1$. The second
assertion applies to all $1$-Lipschitz functions when $k=1$.
No ordinary reduction, unit root or smooth reduction is required.

For a family of observations use either bounded polynomial degree or the
second class in Theorem~\ref{t:main}, or their union. In
Section~\ref{s:lift} we construct one determinant $D(z)$ with $D(0)=1$.
In Section~\ref{s:factor} we factor
$p^aD(p^{-k}X)=W(X)U(X)$ with $W$ monic of degree $s$, $W\bmod p=X^s$
and $U$ invertible in $\Z_p[[X]]$. For observation $o$ let $B_{o,h}$ be
its block, and put $N_o(X)=W(X)\sum_{h\ge0}p^{-kh}B_{o,h}X^h$.
These series have uniformly bounded coefficients. Write $R_o$ for the
polynomial remainder of $N_o$ modulo $W$ in bounded series.
\begin{introtheorem}[Visible factors]\label{t:visible}
Let $W_*=W/\gcd(W,(R_o)_o)$, with monic gcd in $\Q_p[X]$. For
$A(Z)=\sum_{i=0}^t a_i Z^i\ne0$ over $\Q_p$ a uniform recurrence
at rate $k$ holds exactly when
\[
              W_*(X)\ \mid\ \sum_{i=0}^t a_i p^{ki}X^{t-i}.
\]
The least monic recurrence is unique, integral and of degree $\deg W_*$.
A common scalar recurrence $E-\lambda$ exists if and only if
$\deg W_*\le1$. For $W_*=X-\alpha$ its multiplier is $p^k/\alpha$.
\end{introtheorem}
Section~\ref{s:visible} proves the criterion. It concerns the observations
with their actual offsets. A vanishing leading amplitude can change the
answer. Deciding that a $p$-adic coefficient vanishes exactly may itself
require a proof.

For a second application take a Laurent polynomial $F$ over $\Z_p$
whose full-dimensional Newton polytope $\Delta$ contains zero in its
interior, and write $r=\#(\Delta^\circ\cap\Z^b)$. Use $a_j=\CT F^j$.
\begin{introtheorem}[Several interior points]\label{t:mixed}
For $d\ge1$, $h_1\ge\cdots\ge h_d\ge0$, arbitrary offsets $q_j\ge0$
and any $1$-Lipschitz $g_i:\Z_p\to\Z_p$,
\[
 v\det\big(B_{h_j}(g_i;q_j)\big)_{1\le i,j\le d}
                  \ \ge\ \sum_{j=r+1}^d h_j.
\]
\end{introtheorem}
Section~\ref{s:mixed} gives a matrix proof and a measure statement.
This bound and Theorem~\ref{t:main} are independent. The first controls
directions, the second controls a linear recurrence in the height.

Theorem~\ref{th:poch} gives an alternative to the diagonal
construction for rational parameters. The lattice comes from shortest
paths, and includes all integral polynomial weights with no degree loss.

\subsection*{Relation to prior work}
Rowland and Yassawi \cite[Theorem 2.1]{RY} construct finite automata for
rational diagonals modulo fixed prime powers. The pole filtration below
uses the Cartier expansion of Beukers and Vlasenko
\cite[\S3, especially (4)]{BV}, with redundant coordinates, digit
translations and a different normalization. Compact-operator
determinants belong to the theory of Serre \cite{Serre}. We give
the determinant estimates directly to specify the loss for moving
cutoffs. The cuts in the last argument use the ghost polynomials of
Mellit and Vlasenko \cite[Propositions 1--4]{MV} and the interior
matrix construction of Vlasenko \cite[\S2]{V}. Sections~\ref{sec:cartier8} and \ref{sec:growing8} below treat fixed accuracy and the case $r=1$.
We do not claim priority for the general operator methods.
\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[node distance=6mm]
\node[ext,text width=58mm] (a) {Cartier expansion \cite{BV}\\digit sections \cite{RY}};
\node[mid,below=of a,text width=58mm] (b) {Pole filtration and minors\\Lemma \ref{l:cart} and Lemma \ref{l:det}};
\node[mid,below=of b,text width=58mm] (c) {Bounded division and factorization\\Lemma \ref{l:division}};
\node[main,below=of c,text width=58mm] (d) {Theorem \ref{t:main}\\uniform recurrence};
\node[main,below=of d,text width=58mm] (e) {Theorem \ref{t:visible}\\shortest visible recurrence};
\node[ext,right=9mm of a,text width=53mm] (f) {Ghost polynomials \cite{MV}\\interior states \cite{V}};
\node[mid,below=of f,text width=53mm] (g) {Matrix cuts\\Lemma \ref{l:cut}};
\node[main,below=of g,text width=53mm] (h) {Theorem \ref{t:mixed}\\mixed heights};
\node[mid,below=of h,text width=53mm] (i) {Matrix measure\\Corollary \ref{c:measure}};
\foreach \a/\b in {a/b,b/c,c/d,d/e,f/g,g/h,h/i}\draw[arr] (\a)--(\b);
\end{tikzpicture}
\end{center}
Dashed boxes give the antecedents of the constructions. The proofs
below rederive the needed estimates. The exact fibre test in the last
section uses only linear algebra over a discrete valuation ring.

\section{A common operator over all precisions}\label{s:lift}
For $0\le i<p$ define $\Lambda_i\sum b_u x^u=\sum b_{pu+i\mathbf1}x^u$.
Index a countable collection of states by
\[
        e_{m,u}=p^{m-1}x^u/Q^m,\quad 0\le u_j\le mD_j,\quad m\ge1.
\]
The symbols designate rational functions and also label separate
coordinates. We impose no independence assumption. Let $v_q$ be the
column of coefficients $[x^{q\mathbf1}]e_{m,u}$. Its entries tend
uniformly in $q$ to zero with increasing $m$.
\begin{lemma}[Integral transitions]\label{l:cart}
There are integral matrices $T_i$ with row $(m,u)$ divisible by
$p^{w(m)}$ such that $v_{pq+i}=T_iv_q$. Each is a contraction
in the weak sense $\|T_i v\|_\infty\le\|v\|_\infty$ on the space
$c_0$ of columns tending to zero.
\end{lemma}
\begin{proof}
Write $e=\lceil m/p\rceil$ and $G=(Q(x^p)-Q(x)^p)/p$. The residue
field is $\F_p$, so $G$ is integral. Using
$\Lambda_i(H(x)K(x^p))=(\Lambda_iH)K(x)$ termwise gives
\[
 \Lambda_i e_{m,u}
 =p^{m-e}\sum_{j\ge0}\binom{e+j-1}{j}
 \frac{p^{e+j-1}\Lambda_i(x^uQ^{pe-m}G^j)}{Q^{e+j}} .
\]
This is the negative binomial series for
$(Q(x^p)-pG)^{-e}$ multiplied by $p^{m-1}x^u Q^{pe-m}$ and
then sectioned. The input to $\Lambda_i$ has degree at most
$p(e+j)D_a$ in variable $a$. Hence the output fits in layer $e+j$.
The series over $j$ converges coefficientwise because
the layer scale tends to zero. Reading the coefficients on the
displayed states gives the rows. An integral row pairs convergently
with a $c_0$ column and the row valuations tend to infinity.
\end{proof}
Let $T=\sum_i T_i$. A word of low digits $i_1,\ldots,i_h$ gives
$v_{qp^h+i_1+\cdots+p^{h-1}i_h}=T_{i_1}\cdots T_{i_h}v_q$.
Consequently the unweighted block is $\ell T^h v_q$ for the finite
numerator row $\ell$ in layer one.

\begin{lemma}[Determinant and resolvent]\label{l:det}
Let $T_n$ be the leading $n$ by $n$ section in layer order.
The coefficientwise limits $D(z)=\lim_n\det(1-zT_n)$ and
$H(z)=D(z)\sum_{j\ge0}T^jz^j$ satisfy
\[
       v([z^j]D)\ge S_j,\qquad
       \|[z^j]H\|_{\rm op}\le p^{-S_j}.
\]
\end{lemma}
\begin{proof}
Each principal minor of size $j$ uses $j$ distinct rows. Its valuation is
at least their weight sum. The terms using a row beyond $n$ have
valuation at least $w_{n+1}$, proving convergence. For the finite
adjugate the coefficient of degree $j$ in each entry is a signed
sum of minors of $T_n$ with $j$ distinct rows and columns, by expanding
the cofactor along identity entries. Thus it satisfies the same bound.
If $\pi_n$ is coordinate truncation, then $\pi_n T\pi_n v\to Tv$ for
each $v\in c_0$, by the norm bound and $\pi_nv\to v$. Uniform
boundedness by one gives the same strong convergence for fixed powers,
by induction. Extend the finite matrices by zero, using the identity
on the complement for the zeroth power. On this complement the
determinant times the inverse contributes the determinant times the
identity, also with the stated bound. Passing to the limit on each
column proves the estimate.
\end{proof}

\section{Division at a prescribed rate}\label{s:factor}
Use the ring $\mathcal B=\Z_p[[X]][1/p]$ of bounded series. Its
coefficient supremum norm is complete, by taking coordinatewise
limits of uniformly Cauchy sequences. We need the open-disc
factor at a specific radius, including the case of ties in the
minimum valuation.
\begin{lemma}\label{l:division}
If $f\in\Z_p[[X]]$ has a unit coefficient and the first occurs in
degree $s$, then $f=WU$ with $W$ monic of degree $s$,
$W\equiv X^s\bmod p$, and $U\in\Z_p[[X]]^\times$.
Division of any $G\in\mathcal B$ by $W$ gives a unique quotient
in $\mathcal B$ and remainder of degree $<s$, both of norm at most
$\|G\|$. The assertion includes $W=1$.
\end{lemma}
\begin{proof}
Start modulo $p$ with $X^s$ and the unit $\bar f/X^s$. Suppose that
the factorization is correct modulo $p^n$. Modulo $p$, write its
error $(f-WU)/p^n$ as $V\bar U+X^sJ$ by taking $V$ to be the
truncation of the error divided by $\bar U$ below degree $s$. Lift
$V,J$ and add $p^nV,p^nJ$ to $W,U$ respectively, keeping $\deg V<s$.
The new error is zero modulo $p^{n+1}$. These unique corrections
converge. For division, let $L$ drop the first $s$ coefficients and
shift down by $s$. The quotient solves
$Y=L(G)-L((W-X^s)Y)$. The second operator has norm at most $1/p$,
so iteration from zero converges to a unique solution of norm
at most $\|G\|$. Then $G-WY$ has the required degree and norm.
\end{proof}
Set $a=\max_{j\ge0}(kj-v([z^j]D))$. The constant term gives $a\ge0$,
and Lemma~\ref{l:det} gives $a\le C_k$. Apply Lemma~\ref{l:division}
to $p^aD(p^{-k}X)$. We obtain $s\le N_k$, $v(W(0))=a$, and
\[
        L_k(z)=\frac{W(p^kz)}{W(0)}
               =D(z)\frac{U(0)}{U(p^kz)}\in\Z_p[z],
   \qquad A_k(Z)=Z^sL_k(1/Z).
\]
Indeed the right expression for $L_k$ is integral as a formal series
and the left expression is polynomial. This also proves monicity of
$A_k$. The formulas are effective given the coefficients of $Q$ to
arbitrary precision. To know $D(p^{-k}X)$ modulo $p^b$ one discards
degrees with $S_j-kj\ge b$ beyond the last possible exception.
For retained positive degrees discard sections past $n$ with
$w_{n+1}\ge b+kj$ for all retained $j$. These estimates suffice
for each lifting step. Precision may be increased before dividing
by $W(0)$, whose valuation is known.

\section{Weighted blocks}\label{s:rec}
\begin{proof}[Proof of Theorem \ref{t:main}]
First use a polynomial $g$. Applying $g(x_1\partial_{x_1})$ to $P/Q$
multiplies the diagonal coefficient by $g(j)$. One Euler
differentiation of $R/Q^m$ gives numerator
$Q\theta R-mR\theta Q$ over $Q^{m+1}$. Degrees therefore stay in
the designated boxes. We may write the resulting numerator row
as an integral row times $p^{-l}$ by putting all terms over $Q^{l+1}$.
Thus if $F_o(z)=\sum_{h\ge0}B_h(g;q)z^h$, the coefficients of
$D(p^{-k}X) F_o(p^{-k}X)$ have valuation at least $-C_k-l$ by
Lemma~\ref{l:det} applied between this row and $v_q$.

For the regularity assumption on $g$ define
$H_h=\sum_{|w|=h}g([w])T_w$, using least significant digits first.
In $H_h-H_{h-1}T$ the weights differ by the effect of the last
digit, hence by a multiple of $p^{k(h-1)}$ for $h\ge1$. Consequently
\[
 \sum_{h\ge0} H_hz^h=
 \left(g(0)I+\sum_{h\ge1}(H_h-H_{h-1}T)z^h\right)
 \sum_{h\ge0}T^hz^h .
\]
The factor on the left of the resolvent has norm at most $p^k$
after scaling $z=p^{-k}X$. Pair with the original row and $v_q$.
The omitted shift from $[w]$ to $[w]+qp^h$ adds a scalar series
with coefficient valuations at least $kh$, so multiplying that
series by $D$ after scaling costs at most $C_k$. We obtain the
second bound $-C_k-k$ for the coefficients of the scaled product.

In both cases write $c=l$ or $c=k$ respectively. Replacing $D$
by $L_k$ preserves the estimate because $U(0)/U(X)$ is integral.
Undoing the scaling at degree $h+s$ gives
\[
       [z^{h+s}] L_k(z)F_o(z)=(A_k(E)B)_h(g;q)
                   \in p^{k(h+s)-C_k-c}\Z_p .
\]
This proves both assertions.
\end{proof}
The same estimates hold for prefixes of length $mp^h$ by summing
over $0\le q<m$. Conversely, a bound for all such prefixes gives
the block bound by subtraction. There is no loss depending on $m$.

\section{Cancellation and scalar descent}\label{s:visible}
\begin{proof}[Proof of Theorem \ref{t:visible}]
The preceding proof gives
$\|N_o\|\le p^{C_k+c-a}$, uniformly over the permitted observations.
For a degree-$t$ polynomial $A$ put $A^\sharp(X)=X^tA(p^k/X)$.
The coefficient of degree $h+t$ in $A^\sharp(X)F_o(p^{-k}X)$ is
$p^{-kh}(A(E)B_o)_h$. The lower degrees are bounded uniformly
since $t$ is fixed and the blocks are integral. Thus the required
condition is uniform boundedness of $A^\sharp N_o/W$.
By Lemma~\ref{l:division} boundedness implies zero remainder, and
zero remainder gives a uniform bound. Polynomial division agrees
with bounded division on polynomials by uniqueness. Hence the test
is $W\mid A^\sharp R_o$ for every $o$. Factoring $W$ in $\Q_p[X]$
gives the single divisibility in the statement. The gcd can also
be taken over a finite subcollection, since the degrees can drop
only finitely many times. This argument gives no a priori bound on
the offsets needed to find that subcollection.

For $e=\deg W_*$ the polynomial $Z^eW_*(p^k/Z)/W_*(0)$ works
and is monic. It divides $A_k$ over $\Q_p$ by multiplication of
reciprocal factors. Every root of a monic integral polynomial is
integral, since a root of negative valuation would leave a unique
term of lowest valuation. Hence this monic factor is integral.
Divisibility forces every other monic solution of degree $e$ to
coincide with it and excludes smaller degrees. If $e=0$ the
observations already have the required rate. This proves the theorem.
\end{proof}

\subsection{Two checks and a limitation}
For $a_j=1$ the unweighted block is $p^h$. The least recurrence at
rate one is $1$, and at rate two it is $Z-p$. This checks that
factors at the boundary slope are removed. A second example shows
that even rational series may have no scalar recurrence. Take
$p=3$ and $a_j=1$ if $j\equiv0\bmod4$, zero otherwise, with
generating function $1/(1-x^4)$. At offset zero,
\[
 B_h(1;0)=\frac{3^h+2+(-1)^h}{4}.
\]
The constant and alternating terms give independent nondecaying
modes. If $A(E)$ gives rate one, then $2A(1)\pm A(-1)=0$ by
taking even and odd heights to infinity. Thus $Z^2-1$ is the
least monic recurrence for this offset. In fact each block is
$3^h/4$ plus a function of $q\bmod4$ and $h\bmod2$, since both
endpoints have these residues. The same answer holds at all offsets.

The rational diagonal assumption covers products $\CT F^j$ with
each Laurent variable having lower exponent at least $-1$, by
using $Q=1-yx_1\cdots x_b F(x)$ and the diagonal in $x,y$.
In particular this includes the two trinomial inputs of
Section~\ref{sec:cartier8} at integral primes. Powers with larger negative
exponents admit a direct variant of Lemma~\ref{l:cart} using the
coefficient $[y^jx^0]$ of $(1-yF)^{-1}$. Use numerator boxes
$0\le u_y\le mD_y$, $|u_i|\le mD_i$ in the Laurent variables,
section by digit $i$ in $y$ and by zero in the others. The same
degree calculation now bounds both signs, and coefficients at
each $y$-degree are finite Laurent polynomials. Replace the count
of states by $(mD_y+1)\prod_i(2mD_i+1)$. This proves the variant.
The method supplies no rational presentation for an arbitrary
Picard--Fuchs solution. It also does not identify a surviving
eigenvalue with a geometric CM character.

\section{Block determinants without an ordinary hypothesis}\label{s:mixed}
We keep the notation of Theorem~\ref{t:mixed}. For a low-first word
$w$ in the base-$p$ digits, let $[w]$ be its value, $n=|w|$, and
$I=\Delta^\circ\cap\Z^b$. Define an $r$ by $r$ matrix
\[
              A(w)_{u,v}=[x^{p^nv-u}]F^{[w]}\qquad (u,v\in I).
\]
In particular $A(\varnothing)=I_r$. The distinguished entry $(0,0)$
is unchanged by high zero padding, though the whole matrix may change.
We retain the high word in every matrix formula.

\begin{lemma}[Matrix cuts]\label{l:cut}
There are matrices $C(w)\in p^{|w|-1}\operatorname{Mat}_r(\Z_p)$
for nonempty words such that
\[
                 A(w)=\sum_{w=w_1\cdots w_l} C(w_1)\cdots C(w_l).
\]
All cuts are into contiguous nonempty pieces, in low-first order.
\end{lemma}
\begin{proof}
Following \cite{MV,V}, put $R_0(H)=H$ and
$R_j(H)=H(x)^{p^j}-H(x^p)^{p^{j-1}}$ for $j\ge1$.
The first difference is zero modulo $p$. Raising congruent integral
polynomials modulo $p^a$ to the $p$th power increases the exponent
to at least $a+1$ for $a\ge1$, by binomial expansion. Thus $p^j$
divides $R_j$. In position $i$, starting at zero, expand by telescoping
\[
         (F^{w_i})^{p^i}=\sum_{j=0}^i R_j(F^{w_i})(x^{p^{i-j}}).
\]
A chosen term spans positions $i-j,\ldots,i$. Cut at every gap crossed
by no chosen interval. Each connected piece of length $l$ costs at
least $l-1$ powers of $p$, since its gaps must all be crossed.
Within each piece the choices are independent after translation.
At a cut after $t$ digits the low exponents $a$ belong to
$[w_{\rm low}]\Delta$, and high exponents are multiples of $p^t$.
For a contributing term $a+u=p^t v'$ with $v'$ integral. Since
$u$ is interior, $[w_{\rm low}]\le p^t-1$ and $0\in\Delta$,
the point $(a+u)/p^t$ is interior by convexity. Thus precisely the
intermediate states $v'\in I$ suffice, and summation is matrix
multiplication. Taking the coefficient matrices of the uncut terms
gives $C$ as claimed.
\end{proof}

Let $M_h(g;w)=\sum_{|b'|=h}g([b'w])A(b'w)$, where $b'$ runs
over all strings of length $h$. The empty high word is denoted by $-$.
We may stack any $d$ rows of such matrices, allowing different starting
states and functions, into $X_h(w)$. Fix $1$-Lipschitz functions.
Cut a partition of $b'w$ at its last cut at or before position $h$,
say $h-t$, counting both ends and the start as cuts when appropriate.
For $t>0$ its next part has length at least $t+1$. Replacing $g([b'w])$
by $g$ on the low $h-t$ digits costs $p^{h-t}$, and the suffix
contributes $p^t$. After summing suffixes the formula is
\begin{equation}\label{eq:cut}
 X_h(w)=\sum_{t=0}^h X_{h-t}(-)C_{t,w}+p^h E_h(w),\qquad
 C_{t,w}\in p^t\operatorname{Mat}_r(\Z_p).
\end{equation}
Here $E_h(w)$ is integral and the same right matrices work for all
rows since no truncated weight depends on a suffix. For $w=-$
only the cut at $h$ occurs.

\begin{proof}[Proof of Theorem \ref{t:mixed}]
Prove the stronger claim for any determinant of $d$ selected columns
of $X_{h_j}(w_j)$, by induction on $d$ and then on the sum of the
heights. Write $\tau(h)$ for the sum of all heights except the
largest $r$, zero when $d\le r$. Integrality settles $d\le r$ and
total height zero.

At each total first take all high words empty. When
$h_1=h_{r+1}$ there are at least $r+1$ columns from the same
$d$ by $r$ matrix, so the determinant is zero. Otherwise split the
first column by fixing its top $h_1-h_{r+1}$ free digits. This is
exactly a sum of columns at height $h_{r+1}$ with the corresponding
high words, preserving their length including high zeros. The total
decreases and $\tau$ stays fixed. The induction proves the
empty-word case.

For general high words expand by \eqref{eq:cut}. Each shortened
column contributes $t_j$ to the valuation and leaves height $h_j-t_j$.
The function $\tau$ is the minimum over sums of $d-r$ coordinates,
so shortening costs at most $\sum t_j$. Use the empty-word case at
the same or a smaller total. For terms with error columns expand along
those columns. Each deleted column supplies $h_j$ and deletion costs
at most $h_j$ in $\tau$, even if fewer than $r$ columns remain.
Apply induction in dimension to the complementary minors. This
proves the stronger claim. Select starting and terminal state zero
and a word for each $q_j$ to obtain the theorem.
\end{proof}

\begin{corollary}[Matrix measure]\label{c:measure}
Suppose $B_1=M_1(1;-)$ is invertible modulo $p$, and set
$B_h=M_h(1;-)$. There is a bounded matrix-valued measure of mass
$I_r$ on $\Z_p$ whose integral $L(g)$ satisfies
\[
 M_h(g;w)\equiv L(g)M_h(1;w)\pmod{p^h}
\]
for every $1$-Lipschitz $g$ and every high word.
\end{corollary}
\begin{proof}
The singleton cuts give $B_h\equiv B_1^h\bmod p$. Stack the $r$
unweighted rows and one chosen weighted row. Take the first $r$
columns from height $H\ge h$ with high word empty and the last
from height $h$ with high word $w$. The proved bound on the
determinant is $h$. Subtract the combination of the top rows with
coefficients given by the chosen row of $M_H(g;-)B_H^{-1}$.
Expanding along the bottom row and cancelling the unit determinant
gives the required congruence with $L$ replaced by this matrix
ratio. Taking $w=-$ proves that the ratios are Cauchy. Their limits
are linear in $g$ with norm at most one. Every locally constant
integral function becomes $1$-Lipschitz after multiplication by some
$p^a$. The same ratios therefore converge for it, and by uniform
approximation also for continuous functions. Their values on ball
indicators give the measure, finitely additive on compact opens.
The constant function gives the identity.
\end{proof}
The argument allows any number of interior states. In dimension
one the extra states can be necessary. At $p=3$ take
$F=x^{-1}+x^2$, with two interior lattice points. Then
$a_j=0$ unless $3\mid j$, so at this prime the first digit alone
is insufficient to illustrate mixing. A direct example at $p=2$
uses the same $F$. For weights $1,j$, height one and offsets $0,1$
the columns are $(1,0)^{\mathsf t}$ and $(3,9)^{\mathsf t}$.
The determinant is odd, disproving a universal one-state bound.

\section{Exact rows through a collision}\label{s:exact}
Here the objective is exact equality at every cutoff, as opposed
to the asymptotic rate in Theorem~\ref{t:visible}. Suppose a
matrix transfer is supplied in the form $S(bn)=MT(n)+B(n)$
with $T(0)=0$. The endpoint $B$ must be retained. Over a discrete
valuation ring $R$ with uniformizer $\pi$ let the columns $t_n=T(n+1)-T(n)$
and the rows $\ell M,\eta$ be integral. In their common finite
free ambient module the submodule generated by the $t_n$ has
a finite set of generators $V$ arranged as columns, by Noetherianity.
Write $a=\ell MV$ and $c=\eta V$.
\begin{proposition}[Scalar and jet tests]\label{p:fibre}
For $e\ge1$ the comparison $\ell S(bn)-\lambda\eta T(n)
\equiv\ell B(n)\bmod\pi^e$ at every $n$ has an integral multiplier
if and only if the following test succeeds. If $c\equiv0$, require
$a\equiv0$ at that precision. Otherwise choose $j$ with
$t=v_\pi(c_j)=\min_i v_\pi(c_i)<e$. The exact conditions are
\[
      v_\pi(a_j)\ge t,\qquad
      v_\pi(a_i c_j-a_j c_i)\ge e+t\quad\text{for all }i.
\]
All solutions then satisfy $\lambda\equiv a_j/c_j\bmod\pi^{e-t}$.
For exact descent replace the second condition by zero cross products
and use the zero-row alternative over $R$.
\end{proposition}
\begin{proof}
Subtraction of consecutive cutoffs and summation are inverse
operations here. The comparison is thus $a=\lambda c$ at the
stated precision. Substituting an integral solution into the
minors gives the necessary conditions, since both $c_i$ and
$c_j$ are multiples of $\pi^t$. Conversely the quotient $a_j/c_j$
is integral and division of each minor by $c_j$ proves sufficiency.
The $j$th coordinate forces the claimed residue class, and every
change by $\pi^{e-t}$ preserves all coordinates. The same division
proves the exact assertion.
\end{proof}
Taking $R=K[[z]]$ tests a moving parameter including its derivatives.
For $a=(z,z+z^2)$ and $c=(z,z)$ all tests at precision two pass,
but precision three fails since the minor has order three and four
is required. For $a=(1,1)$ and $c=(z,z)$ all minors vanish, yet the
only generic multiplier has a pole. At a singular fibre additional
summands may become available, so the given generators must generate
the actual special-fibre observations as well. On a normal integral parameter curve
one tests the generic quotient at each local discrete valuation ring.
When the generic denominator row is nonzero the quotients coincide
as rational functions, hence glue wherever all valuations are
nonnegative. This argument requires a supplied transfer and observed
rows. It does not construct a global geometric eigenline.

\input{languages}

\input{binomial12}
\section{Which part of the calculation survives a change of family?}
\label{sec:intro}
A truncated sum remembers its last index. For instance, the symmetry
$k\leftrightarrow m-k$ makes the complete sum of
$(m-2k)\binom{m}{k}^2$ vanish. At a cutoff $1\le n\le m$ the same
weight instead gives
\[
 \sum_{k=0}^{n-1}(m-2k)\binom{m}{k}^{\!2}
 =\frac{n^2}{m}\binom{m}{n}^{\!2}.
\]
For $m=4$ and $n=2$ the answer is $36$. Dropping this endpoint
would destroy the entire signal. Section~\ref{sec:bin} proves the
identity and explains how its size changes under a prime dilation.

The common structure is a space of weights modulo weighted
differences, together with the endpoint of a chosen primitive.
Its finite-dimensional part carries moments. To pass from the
quotient back to a finite sum one must retain that primitive.
The issue is familiar in hypergeometric summation
\cite{Gosper}. Here we start with a certificate and ask what
information can be transported through it. The existence of
suitable certificates, analytic bounds and a Frobenius action
must be established for the particular family.

Two ways of making the calculation finite lead to different tests.
Section~\ref{sec:many8} truncates a local analytic row by total
degree. A grid of starting directions then detects the first term
that survives. Section~\ref{sec:cartier8} starts with a Laurent
polynomial and fixes the modulus instead. This allows a uniform
test over all blocks even in the absence of a geometric description
of the surviving moments.

For the bridge to the fourth column in the comparison paper take
$c_k=(4k)!g^k/(k!)^4$, $D(k)=k^3$ and
$A(k)=256g(k+1/4)(k+1/2)(k+3/4)$. Then the operator
$\mathcal L$ of the next section equals $-K_g$ in Comparison,
Lemma 10.2. A quotient $Q$ in that paper is therefore the
primitive $-Q$ here. The term $-c_n n^3 Q(n)$ and the fourth
entry $Q(0)$ use the same quotient with the indicated sign.
This specializes the block identity without invoking a regulator.

\newpage
\section{A block identity and its scalar projection}\label{sec:block}
Fix a field $K$ of characteristic zero and an integer $b\ge1$.
Columns are written on the right of matrices. Let $c_k,A(k),D(k)\in K$
for $k\ge0$, with
\begin{equation}\label{eq:rec}
 D(0)=0,\qquad c_k A(k)=c_{k+1}D(k+1).
\end{equation}
For a column $Q$ define
$(\cL Q)(k)=A(k)Q(k+1)-D(k)Q(k)$.
Let $f_j\in K^d$ be the long summands and $r(k)\in K^e$ the short
weights. Set
\[
 S(N)=\sum_{j=0}^{N-1} f_j,\qquad
 T(n)=\sum_{k=0}^{n-1} c_k r(k).
\]
Thus $T$ can record a value, its first moment and further moments.
The two columns may have different sizes.

\begin{main}[Transfer with an endpoint]\label{thm:A}
For a fixed $d$ by $e$ matrix $M$ and a sequence $Q(k)\in K^d$,
the block identity
\begin{equation}\label{eq:local}
 \sum_{i=0}^{b-1} f_{bk+i}=c_k\big(Mr(k)+(\cL Q)(k)\big)
 \quad(k\ge0)
\end{equation}
is equivalent to the following identity at every cutoff,
\begin{equation}\label{eq:global}
 S(bn)=MT(n)+c_nD(n)Q(n)\qquad(n\ge0).
\end{equation}
Neither invertibility of $M$ nor nonvanishing of $c_k$ is required.
\end{main}
\begin{proof}
Write $B(k)=c_kD(k)Q(k)$. By \eqref{eq:rec},
$c_k(\cL Q)(k)=B(k+1)-B(k)$, also at a zero of $c_k$.
Summing \eqref{eq:local} over $0\le k<n$ gives \eqref{eq:global}
because $B(0)=0$. Conversely, subtraction at $n=k+1$ and $n=k$
in \eqref{eq:global} gives the long block on the left and
$Mc_kr(k)+B(k+1)-B(k)$ on the right. This proves Theorem~A.
\end{proof}

\begin{corollary}[Which scalar rows survive?]\label{thm:B}
Let $W$ be the span of $c_kr(k)$ in $K^e$. Fix rows $\ell$ and
$\eta$ of lengths $d$ and $e$, and $\lambda\in K$. Under
\eqref{eq:local} the identity
\[
 \ell S(bn)-\lambda\eta T(n)=\ell B(n)\quad(n\ge0)
\]
holds precisely when $\ell M-\lambda\eta$ vanishes on $W$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:A}, the proposed identity is equivalent to
$(\ell M-\lambda\eta)T(n)=0$ for all $n$. Each $T(n)$ belongs
to $W$ and each generator of $W$ equals $T(k+1)-T(k)$.
The two spans therefore agree. This proves Corollary~B.
\end{proof}
For example, if $M=I_2$ and all short summands are multiples of
$(1,1)^{\mathsf t}$, the two coordinate rows agree on every short
sum. Requiring equality on $K^2$ would incorrectly discard that
scalar comparison.

\subsection*{How to read the certificate}
A useful way of producing \eqref{eq:local} is to write the left
side as $c_k F(k)$ by a product formula. The next step is to solve
$F=Mr+\cL Q$. One can avoid dividing by $c_k$ if the product
formula remains valid at its zeros. Replacing $F$ by $F+\cL H$
keeps the same remainder and replaces the endpoint by
\[
        B(n)+c_nD(n)H(n).
\]
This is the precise sense in which the quotient forgets part of
a truncated sum. The equation is a difference equation in $k$.
A geometric Frobenius structure is additional data.

\newpage
\section{Dependencies for the analytic construction}\label{sec:strategy}
Theorem~A has three uses. We can project the moment column,
iterate the transfer, or choose a weight that leaves only an endpoint.
The last route gives an explicit binomial evaluation. Combining
that evaluation with a classical congruence gives a valuation bound.
\begin{center}
\begin{tikzpicture}[node distance=7mm and 8mm,
every node/.style={align=center,font=\small},
b/.style={draw,rounded corners=1.6pt,text width=53mm,inner sep=4pt},
m/.style={b,thick,fill=black!5},
ex/.style={b,dashed,draw=citeblue},
a/.style={-{Stealth[length=2mm]},semithick,draw=urlgreen}]
\node[b](rec){Coefficient recurrence \eqref{eq:rec}\\and block certificate \eqref{eq:local}};
\node[m,below=of rec](a){Theorem~\ref{thm:A}\\exact endpoint \eqref{eq:global}};
\node[m,below left=6mm and 4mm of a.south](b){Corollary~\ref{thm:B}\\scalar projection};
\node[b,below right=6mm and 4mm of a.south](c){Lemma~\ref{lem:iter}\\successive endpoints};
\node[ex,below=of b](e){Jacobsthal's congruence\\\cite[Lemma 5.1]{Straub}};
\node[b,below=of c](d){Binomial endpoint\\\eqref{eq:bin} in Section~\ref{sec:bin}};
\node[m,below=5mm of e.south east,anchor=north,xshift=4mm](f){Proposition~\ref{prop:power}\\valuation of the example};
\draw[a](rec)--(a);\draw[a](a.south)-|(b.north);\draw[a](a.south)-|(c.north);
\draw[a](a.east)--++(35mm,0) -| ([xshift=4mm]c.east) |- (d.east);
\draw[a](d.south)--++(0,-2.4mm)-|([xshift=14mm]f.north);
\draw[a](e.south)--++(0,-2.4mm)-|([xshift=-14mm]f.north);
\end{tikzpicture}
\end{center}
\noindent\small The dashed box supplies the external arithmetic input.
The binomial example uses the zero remainder in Theorem~A.
The iteration lemma and Corollary~B apply separately.\normalsize

\begin{lemma}[Composition]\label{lem:iter}
Suppose that adjacent families satisfy
$S_j(bn)=M_jS_{j+1}(n)+B_j(n)$ for $0\le j<t$ and all $n$.
Put $P_0=I$ and $P_j=M_0\cdots M_{j-1}$ for $1\le j\le t$,
with compatible column dimensions. Then
\[
 S_0(b^t n)=P_t S_t(n)+
 \sum_{j=0}^{t-1} P_j B_j(b^{t-1-j}n).
\]
\end{lemma}
\begin{proof}
Subtract $P_{j+1}S_{j+1}(b^{t-j-1}n)$ from
$P_j S_j(b^{t-j}n)$. The difference is
$P_j B_j(b^{t-1-j}n)$. Summing cancels all interior columns.
\end{proof}
For example, the signed switch
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
has $J^2=-I$. Iterating a constant matrix $pJ$ twice gives
$-p^2S(n)+pJ B(n)+B(pn)$. A permutation of the two coordinates
alone would change the sign of the leading term. This elementary
check does not determine which matrix a geometric family supplies.

\subsection*{Why one cannot drop the first endpoint}
For a prime $p$, suppose $B(n)$ lies in $p^a n^a\Z_p^2$ for each
$n\ge1$, with $a\ge1$. Then $pJ B(n)$ lies in
$p^{a+1}n^a\Z_p^2$, whereas $B(pn)$ lies in
$p^{2a}n^a\Z_p^2$. Since $2a\ge a+1$, the two-step error lies in
$p^{a+1}n^a\Z_p^2$. For $a>1$, taking
$B(n)=p^a n^a(1,0)^{\mathsf t}$ shows that the second coordinate
has valuation exactly $a+1$ at $n=1$. The term introduced in
the first step can determine the precision at the second.

\newpage
\section{An example at every binomial power}\label{sec:bin}
Let $r,m\ge1$ and $0\le n\le m+1$. Consider
\[
 W_r(m,n)=\sum_{k=0}^{n-1}\big((m-k)^r-k^r\big)\binom{m}{k}^{\!r}.
\]
Set $c_k=\binom{m}{k}^r$ with value zero outside $0\le k\le m$,
$A(k)=(m-k)^r$ and $D(k)=k^r$. The adjacent binomial identity
$(m-k)\binom{m}{k}=(k+1)\binom{m}{k+1}$ gives \eqref{eq:rec}.
For the constant primitive $Q=1$ we have a zero moment remainder.
Apply Theorem~\ref{thm:A} with $b=1$, $M=0$ and
$f_k=c_k\big((m-k)^r-k^r\big)$. This gives
\begin{equation}\label{eq:bin}
 W_r(m,n)=n^r\binom{m}{n}^{\!r}.
\end{equation}
At $n=m+1$ both sides vanish. At $r=2$ the weight is $m(m-2k)$,
giving the identity on the first page. The full sum alone cannot
distinguish these nonzero boundary values.

\begin{proposition}\label{prop:power}
Let $p\ge5$ be prime, $1\le n<m$, and $r\ge1$. Write
$\ord$ for the valuation with $\ord(p)=1$, and put
$U=\binom{pm}{pn}/\binom mn$. Then
\begin{align*}
 \ord\big(W_r(pm,pn)-p^rW_r(m,n)\big)
 &=r+\ord(W_r(m,n))+\ord(r)+\ord(U-1)\\
 &\ge r+\ord(W_r(m,n))+\ord(r)\\
 &\hspace{7mm}{}+3+\ord\big(mn(m-n)\big).
\end{align*}
\end{proposition}
\begin{proof}
Jacobsthal's binomial congruence in the form
\cite[Lemma 5.1, (34)]{Straub} applies with $a=m$ and $b=n$.
We have $p\nmid12$ and the sign in that lemma is positive. Thus
$\ord(U-1)\ge3+\ord(mn(m-n))$. The quotient matters since
$\binom mn$ need not be a unit. Also $U>1$ as a rational number.
Among the $pn$-subsets of $m$ disjoint blocks of size $p$, the
unions of $n$ blocks form a proper subset, since $0<n<m$.

For $x=1+z$ with $t=\ord(z)\ge1$ and $z\ne0$, if $p\nmid s$
and $s>0$, then $\ord(x^s-1)=t$. The linear term is $sz$ and
all later terms have valuation at least $2t$. In $x^p-1$ the
linear term has valuation $t+1$, the terms of degrees $2$ through
$p-1$ have valuation at least $2t+1$, and $pt>t+1$.
Writing $r=sp^a$ gives $\ord(U^r-1)=\ord(U-1)+a$ by iteration.
Now factor the difference using \eqref{eq:bin} as
$p^r W_r(m,n)(U^r-1)$.
\end{proof}
For $(p,m,n,r)=(5,2,1,2)$ the quotient $U$ is $126$.
The difference is $100(126^2-1)=1\,587\,500$, of valuation five.
This example separates the contribution of the boundary weight
from the classical binomial congruence.

\subsection*{An elementary check of the first three powers}
For $1\le n<m$, cancelling the factors with indices divisible
by $p$ in the factorial product gives
\[
 U=\prod_{\substack{1\le j<pn\\p\nmid j}}
       \left(1+\frac{p(m-n)}{j}\right).
\]
On these indices write $H_i=\sum j^{-i}$. Inversion permutes the
nonzero residues and each occurs $n$ times, so
$H_2\equiv n\sum_{a=1}^{p-1}a^2\equiv0\bmod p$ for $p\ge5$.
Replacing $j$ by $pn-j$ gives
$2H_1=\sum pn/(j(pn-j))\equiv-pnH_2\bmod p^2$.
In the product the linear term thus vanishes modulo $p^3$.
The quadratic term does too, since its coefficient is
$(H_1^2-H_2)/2$. Every higher term contains $p^3$.
This recovers $U\equiv1\bmod p^3$ directly. The factor
$mn(m-n)$ in Proposition~\ref{prop:power} uses the stronger
arithmetic input.

\newpage
\section{How a difference detects a coefficient}\label{sec:filter}
Here is a scalar calculation that explains the role of higher shifts
in a normalized endpoint. It requires a fixed analytic function.
A sequence of arbitrary values at successive cutoffs does not
supply this hypothesis.

Fix a prime $p$, an integer $a\ge0$ and $u\in\Z_p^\times$.
Let $F(X)=\sum_{j\ge0}b_jX^j$ have integral coefficients tending
to zero $p$-adically. For $s\ge0$ set
\[
 x_s=up^s,\qquad d_s=x_s^a F(x_s),\qquad (Ed)_s=d_{s+1}.
\]
For a finite set $J\subset\Z_{\ge0}$ put
\[
 P_J(Z)=\prod_{i\in J}(Z-p^{a+i}),\qquad
 q=\min\{j\ge0:j\notin J,\ b_j\ne0\},
\]
when this minimum exists. An empty product is one.

\begin{proposition}\label{prop:shift}
If $q$ exists, put $h=\ord(b_q)+\sum_{i\in J}(a+\min(i,q))$.
Then for every $s>h$ one has
\[
 \ord((P_J(E)d)_s)=(a+q)s+h,\qquad
 \lim_{s\to\infty}\frac{(P_J(E)d)_s}{x_s^{a+q}}
   =b_q P_J(p^{a+q}).
\]
If $q$ does not exist then $P_J(E)d$ is identically zero.
\end{proposition}
\begin{proof}
The monomial sequence $x_s^{a+j}$ has shift eigenvalue $p^{a+j}$.
Since $P_J(E)$ is a finite linear combination of shifts of
convergent series,
\[
 (P_J(E)d)_s=\sum_{j\notin J} b_j P_J(p^{a+j})x_s^{a+j}.
\]
This gives the zero case. For $i\ne q$, the factor
$p^{a+q}-p^{a+i}$ has valuation $a+\min(i,q)$, since the
remaining factor is up to sign $1-p^{|q-i|}$. After dividing by
$x_s^{a+q}$ the first term has valuation $h$. The entire tail
belongs to $p^s\Z_p$, because $j-q\ge1$ and the series converges.
This proves both assertions.
\end{proof}

Take $a=4$ and $J=\{0,2,3,4\}$. If $b_1=0$ and $b_5\ne0$,
then $q=5$ and the slope is nine. Adding $5$ to $J$ gives slope
ten when $b_6\ne0$. If $b_1$ were nonzero the first slope would
be five. This example explains why proving a missing coefficient
matters. For varying factorial prefactors one must first control
their own changes under $E$. The numerical slopes alone do not
identify a period.

\subsection*{A numerical example without interpolation}
With $u=1$ let $F(X)=1+X^2+X^3+X^4+X^5+X^6$ and use the same
$a=4$ and $J$. The filtered sequence has exactly two terms,
\[
 (P_J(E)d)_s=P_J(p^9)p^{9s}+P_J(p^{10})p^{10s}.
\]
For both multipliers the four factor valuations are $4,6,7,8$.
The first summand therefore has valuation $25+9s$, the second
$25+10s$. They are distinct as soon as $s\ge1$, so the first
valuation is exact throughout that range. Applying $E-p^9$
kills the first term and introduces the factor $p^{10}-p^9$
of valuation nine in the second. The new valuation is
$34+10s$ at every $s\ge0$. These offsets refer to this polynomial
example. A different normalization can change both offsets.

\newpage
\input{minimal7}
\input{many8}
\input{growing8}
\newpage
\input{poch13}
\section{Limitations and open problems}\label{sec:open}
A useful generalization would provide the input to
Theorem~\ref{thm:A} and specify when it varies analytically.
The following tests make that goal precise.

\subsection*{Existence of the decomposition}
Take a space $\mathcal U$ of weights and a space $\mathcal P$ of
primitives with $\cL\mathcal P\subseteq\mathcal U$. The quotient
$\mathcal U/\cL\mathcal P$ records the remainders. If classes of
$r_1,\ldots,r_e$ span it then each weight is a combination of
these representatives plus a difference, by the definition of
a quotient. A decomposition with integral coefficients and a bound
on the norm of the primitive requires additional information.
Which parameter collisions preserve both properties? The terminating
tests of weighted endpoint summation offer examples. Repeated factors require derivative
conditions as well as values.

\subsection*{Descent to a scalar}
In a family with moving parameters the short column can belong
to a different fibre. A proposed scalar comparison must specify
a row on each fibre and check the restrictions of the transported
rows to the actual moment spaces. A trace or determinant on its own
cannot distinguish $J$ from $-J$ in Section~\ref{sec:strategy}.
Can a correspondence select the rows uniformly, including at
branch points? This is a geometric question even when all the
finite identities have already been established.

\clearpage
\section{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{IV/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

Run \texttt{python3 -B blocks.py} in \texttt{IV} with Python 3.11
or later and SymPy 1.14. The script compares finite Cartier
expansions with direct coefficients, checks the mixed-height estimate
by integer determinants and tests the jet criterion by enumeration.
The tests are independent of the proofs. The analytic factorization
does not rely on a numerical root finder.
\section*{Provenance statement}
ChatGPT and Codex assisted in deriving the arguments,
writing the text and executing the checks. Independent human review
and any claim of priority remain pending.

\end{document}

%% file: languages.tex
\section{A common operator for weighted words}\label{sec:words}
The preceding argument does not require commutation of the digit
operators, or even an expansion in a particular base. Here is the
version we use when carries or additional finite memory are present.
It also allows the observable to depend on several input streams.

Let $\Sigma$ be any finite alphabet. On $c_0(\Z_p)$ take integral
matrices $T_i$, $i\in\Sigma$, whose $j$th rows have valuation at
least $w_j$, where $0\le w_1\le w_2\le\cdots$ tend to infinity.
Finite spaces are allowed by adding zero rows of arbitrarily large
weights. Attach arbitrary integral $r$ by $r$ matrices $B_i$.
Put $U_i=T_i\otimes B_i$ in interlaced order, $U=\sum_i U_i$.
For a word $a=i_1\cdots i_h$ set $U_a=U_{i_1}\cdots U_{i_h}$,
$U_\varnothing=1$. Count words of length exactly $h$, with all zero
digits retained. Define $S_n',C_k',N_k'$ as in the introduction,
repeating each $w_j$ exactly $r$ times.

\begin{theorem}[Finite memory and perturbations]\label{th:word}
Fix $k\ge1$. There is a single monic polynomial $A$ of degree
$s\le N_k'$ over $\Z_p$, depending only on $U,k$, for the following
observations. Take any integral bounded row $l$, integral $c_0$
column $v$, and functions $b(a)\in\Z_p$ with
$v_p(b(ai)-b(a))\ge k|a|-c$ for $c\ge0$. For any errors
$v_p(e_h)\ge kh-c$ put
\[
 F_h=l\left(\sum_{|a|=h}b(a)U_a\right)v+e_h .
\]
Then $v_p((A(E)F)_h)\ge k(h+s)-C'_k-k-c$.
For constant $b$ the loss $k$ can be omitted. For an arbitrary
family with fixed loss the scalar cancellation rule of
Section~\ref{s:visible} gives its minimal polynomial at this rate.
\end{theorem}
\begin{proof}
In row $(j,t)$ every entry of $U_i$ contains an entry of row $j$
of $T_i$ as a factor. The same row bound holds after summing.
Pairings converge because every input column tends to zero, and
the row estimate puts the output back in $c_0$. Lemma~\ref{l:det}
uses precisely these row bounds. Write $D,H$ for its two series
for $U$. After substitution $z=p^{-k}X$ all coefficients of both
have valuation at least $-C'_k$.
For $Y_h=\sum b(a)U_a$ at length $h$, separate the last letter:
\[
 Y_h-Y_{h-1}U=\sum_{|a|=h-1,i\in\Sigma}
 (b(ai)-b(a))U_aU_i .
\]
The difference has norm at most $p^{c-k(h-1)}$, irrespective of
the number of terms. Multiply $\sum Y_h z^h$ on the right by
$1-zU$ and then by $H$. At the scaled variable the first product
costs at most $c+k$ powers, or zero when $b$ is constant. The
second multiplication costs at most $C'_k$. The error series
multiplied by $D$ costs at most $c+C'_k$. These bounds persist under
the two pairings and addition. Apply the distinguished factorization
of Section~\ref{s:factor} to $D$, removing the unit as in
Section~\ref{s:rec}. The coefficient of index $h+s$ gives the
asserted estimate. All operations in the cancellation argument use
only the scaled bound, so it applies unchanged.
\end{proof}

\begin{corollary}\label{c:lang}
In Theorem~\ref{t:main} one may multiply each summand by
$u B_{i_1}\cdots B_{i_h}v'$ for integral initial and terminal data
and digits of $j-qp^h$ read from the units upwards. Use $C_k',N_k'$
in place of $C_k,N_k$. The degree loss $l$ for polynomial weights
and the regularity loss $k$ are unchanged.
\end{corollary}
\begin{proof}
The tensor product of the numerator row with $u$ and of $v_q$ with
$v'$ separates each summand into the two claimed factors. For a
polynomial insert the Euler numerator from Section~\ref{s:rec} and
use constant $b=1$. Clearing $p^l$ and then dividing gives exactly
the stated loss. For the second case take $b(a)=g([a])$. Appending
a letter changes the represented integer by a multiple of $p^{|a|}$.
Restoring the omitted $qp^h$ gives an admissible $e_h$ with $c=0$.
\end{proof}

For instance take the constant diagonal $a_j=1$ at $p=2$, with
$B_0=I$ and $B_1$ interchanging two states. Starting and ending at
the first state counts even digit sums. The two counts are equal
at every positive height by toggling the first digit, giving
$1,1,2,4,\ldots$ for the first count. Their difference is
$1,0,0,\ldots$. The eigenvalue $2$ is visible for the first
observation at rate $k>1$ and invisible for the difference.
At $k=1$ both sequences already have the required rate. A condition
on terminal states can thus change the shortest recurrence.
For a transfer with an endpoint the endpoint must be observed as
well, as the next calculation illustrates.

%% file: binomial12.tex
\subsection{Multiple binomial sums and the integral model}
\begin{corollary}\label{c:bls}
Let a univariate sequence over $\Q$ be a multiple binomial sum
in the sense of Bostan, Lairez and Salvy. For every prime outside
a finite set depending only on a rational diagonal presentation,
the conclusions of Corollary~\ref{c:lang} hold at every rate $k$.
The same conclusion holds at an individual prime whenever an
integral normalized diagonal presentation is supplied. This
includes presentations with any number of auxiliary variables.
\end{corollary}
\begin{proof}
By \cite[Theorem 3.5]{BLS} its generating function is the diagonal
of a rational function regular at the origin. Choose a numerator
and denominator with rational coefficients and divide both by the
nonzero constant term of the denominator. Only finitely many primes
divide any resulting coefficient denominator. At every other prime
the chosen presentation has integral numerator and denominator and
constant term one in the latter. The Cartier construction now works
at that prime with the coordinate degrees of this single
presentation. Apply Corollary~\ref{c:lang}. The argument at a
specified prime starts directly with the integral presentation.
\end{proof}
For example $\binom{2j}{j}^2$ comes from
$(1-x-y)^{-1}(1-u-v)^{-1}$ by reading the coefficient of
$x^jy^ju^jv^j$. Each factor contributes $\binom{2j}{j}$ by the
binomial theorem, and there are no excluded primes. Conversely,
an abstract globally bounded differential equation alone supplies
neither a rational presentation nor an integral model at a specified
prime. No conjecture providing such a presentation is used here.

%% file: minimal7.tex
\section{The shortest uniform difference for a moving matrix}
\label{sec:minimal7}
The scalar calculation has a matrix version. We ask for the
shortest recurrence that removes a prescribed number of terms
for every starting column. This distinction matters when a
particular family supplies only a few columns. There is a second
distinction between a cancellation in characteristic zero and
one that holds only at a fixed precision.

Let $O$ be the integers of a finite extension $K/\Q_p$ with
valuation $v(p)=1$. Put $b=p^h$, $h\ge1$, and let $M(X)$ be
an integral restricted $d$ by $d$ matrix. A restricted series
has coefficients tending to zero. Choose an integral restricted
row $f$, a nonnegative integer $a$ and data
\[
 X_{s+1}=bX_s,\qquad Y_{s+1}=M(X_s)Y_s,\qquad
 z_s=X_s^a f(X_s)Y_s .
\]
One step can represent an entire periodic orbit. For example,
with successive matrices $M_i$ on the individual arrows use
$M(X)=M_{h-1}(p^{h-1}X)\cdots M_0(X)$.
The order of the factors is essential. An inhomogeneous update
$Y'=M Y+c$ is included by adjoining a last coordinate one and
using the block matrix with top row of blocks $(M,c)$ and last
row $(0,1)$. Uniformity on this affine slice implies uniformity
on its linear span by taking differences.

\subsection{Universal cancellation and its converse}
Fix $k\ge1$. On the $dk$-dimensional space of rows
$J_k=(K[X]/X^k)^{1\times d}$ define
\[
 T g=b^a g(bX)M(X)\pmod {X^k}.
\]
Use $\widetilde T$ for the operation before truncation and
write $f_k$ for the truncated row. Let $\mu$ be the monic
polynomial of smallest degree with $\mu(T)f_k=0$, taking
$\mu=1$ if $f_k=0$. This is the first linear dependence
in $f_k,Tf_k,T^2f_k,\ldots$ solved for its last term.

\begin{main}\label{thm:minimal7}
For $P\in O[Z]$ the following conditions are equivalent.
\begin{enumerate}
\item $\mu$ divides $P$ in $O[Z]$.
\item $P(\widetilde T)f$ is divisible by $X^k$ in the integral
restricted series.
\item For every $X_0=p^t$ with sufficiently large integer $t$
and every $Y_0\in O^d$, the value $(P(E)z)_0$ has valuation
at least $(a+k)t$.
\end{enumerate}
The polynomial $\mu$ is integral of degree at most $dk$, and
\[
 \mu(Z)\ \bigm|\ \prod_{j=0}^{k-1}
           \det(ZI-b^{a+j}M(0)).
\]
For arbitrary integral initial data, any such $P$ satisfies
$(P(E)z)_s\in X_s^{a+k}O$ at every step.
\end{main}
\begin{proof}
The coefficient of degree $j$ in $\widetilde T g$ is
$\sum_{i=0}^j b^{a+i}g_i M_{j-i}$ in coefficient notation.
The diagonal blocks are therefore right multiplication by
$b^{a+j}M(0)$. Their characteristic polynomials multiply to
the displayed product, which annihilates the whole space.
Division with remainder by $\mu$ proves that every annihilator
of $f_k$ is a multiple of $\mu$ over $K$. Its roots are integral
since the product is monic integral. As $O$ is integrally closed,
the coefficients of $\mu$ lie in $O$. Monic division now works
in $O[Z]$, proving the first equivalence.

Induction on the shift gives the exact identity
\[
 (P(E)z)_s=X_s^a (P(\widetilde T)f)(X_s)Y_s.
\]
This proves the estimate from divisibility. Conversely, let $j<k$
be the least nonzero degree in the resulting row and take a
coordinate having nonzero coefficient $c$ there. Use that basis
column at the starting point. For $t>v(c)$ the leading term
has valuation $(a+j)t+v(c)$, strictly smaller than every
subsequent term and than $(a+k)t$. This proves the converse.
\end{proof}

One can compute $\mu$ without a large companion matrix. Begin
with $g=f$ and traverse $j=0,\ldots,k-1$. At stage $j$ take the
monic polynomial of lowest degree killing the row $[X^j]g$
under right multiplication by $b^{a+j}M(0)$. Apply this polynomial
in $\widetilde T$ to $g$ and accumulate the product. The new row
starts at degree at least $j+1$. Any polynomial killing the
original row through that degree must contain the factors already
chosen, by monic division at each successive degree. Induction
shows the product is exactly $\mu$. This proves minimality even
when the same root occurs at two different stages.

\subsection{Resonance and the choice of a frame}
Take $a=0$, $b=p$, $f=(1,0)$ and
\[
 M(X)=\begin{pmatrix}p&X\\0&1\end{pmatrix}.
\]
Then $(\widetilde T-p)f=(0,X)$ and
$(\widetilde T-p)(0,X)=0$. For $k=2$ the shortest polynomial
is $(Z-p)^2$. Removing the upper right entry gives $Z-p$
with exactly the same constant matrix. For a column with second
entry zero even the former system needs only $Z-p$ on that
trajectory. This explains the quantifier on $Y_0$.

If $G$ is invertible over $O\langle X\rangle$, use
$Y'_s=G(X_s)Y_s$, $M'=G(bX)MG(X)^{-1}$ and $f'=fG^{-1}$.
The row isomorphism $g\mapsto gG^{-1}$ intertwines the two
operators by direct multiplication. The answer is intrinsic
under such changes of frame. A singular change at the origin
can alter the order at which a row first appears.

\subsection{What a prescribed set of starting columns sees}
Let $W\subset K^d$ be a subspace. Write $\pi$ for restriction of
all row coefficients to $W$ and put $D=dk$. The largest
$T$-stable subspace contained in $\ker\pi$ is
\[
 \mathcal N=\bigcap_{i=0}^{D-1}\ker(\pi T^i).
\]
Indeed Cayley--Hamilton supplies all later equations, proving
stability, and every such subspace satisfies the displayed ones.
The minimal polynomial of the class of $f_k$ in $J_k/\mathcal N$
is therefore the shortest monic filter giving order $a+k$ at
every fixed future shift for all starting columns in $W\cap O^d$,
with the order measured in $X_0$. To see necessity repeat the
coordinate argument with an integral basis of $W\cap O^d$ for
each shift. Sufficiency follows from the exact identity at the
initial point applied to $Z^iP(Z)$. The future shifts matter.
A row that kills $W$ once can become visible after multiplication
by $M$. For a single trajectory on which the starting column
depends on $X_0$, further relations may still occur.

This yields a common finite calculation for a periodic signed
return, an analytic factorial block and a scalar Taylor series.
The arithmetic task in each example is to construct the integral
matrix, identify the available columns and compute the first
surviving coefficient. The linear algebra alone supplies none of
the comparisons of absolute periods.

%% file: many8.tex
\newpage
\section{Several moving coordinates and several operators}\label{sec:many8}
An endpoint and a deformation parameter can move at different speeds.
Even if the first moment is a derivative in one variable, the return
map can mix that variable with the others. We give a calculation in
local coordinates and then a second one that starts directly from
the coefficients of a trinomial product. The first works to a fixed
Taylor order in characteristic zero. The second tests all blocks at
a fixed arithmetic precision.

\subsection{Testing the order in every direction}
Keep $K,O,v,d,k$ of Section~\ref{sec:minimal7}. Let $X$ now be an
$n$-tuple with $n\ge1$ and let $\mathfrak m=(X_1,\ldots,X_n)$
in $O\langle X\rangle$. Take a column of substitutions
$\Phi=(\Phi_1,\ldots,\Phi_n)^{\mathsf t}$, where
each of its $n$ entries belongs to $\mathfrak m$. Assume
$L=d\Phi(0)\in p\,{\rm Mat}_n(O)$. This includes power maps with
zero differential. If $X\in p^tO^n$, $t\ge1$, then
$\Phi(X)\in p^{t+1}O^n$, by separating linear and higher terms.
Use an integral restricted matrix $M$ and row $f$ of sizes $d$ by
$d$ and $1$ by $d$, respectively. The full observation, including
any initial vanishing, is now in $f$. Write
\[
 X_{i+1}=\Phi(X_i),\qquad Y_{i+1}=M(X_i)Y_i,\qquad
 z_i=f(X_i)Y_i,\qquad \widetilde T g=g(\Phi)M.
\]
The row space $J$ of polynomials of total degree $<k$ over $K$
is the quotient by terms of order $\ge k$. Set
$D=d\binom{n+k-1}{n}=\dim_K J$. Use $T$ for the induced operator
on $J$ and $f_k$ for the image of $f$.

\begin{main}[Directional test]\label{thm:direction8}
For $P\in O[Z]$ the estimate
\[
 (P(E)z)_0\in p^{kt}O\qquad
 (X_0=p^t u,\ u\in O^n,\ Y_0\in O^d)
\]
at every sufficiently large $t$ holds exactly when $P(T)f_k=0$.
In that case the estimate holds for every $t\ge1$, and at step $i$
it holds with $t+i$ in place of $t$. The shortest monic polynomial
is integral, has degree at most $D$, and divides
\[
 \prod_{j=0}^{k-1}\det\!\left(ZI-
 \operatorname{Sym}^j(L^*)\otimes M(0)^{\mathsf t}\right).
\]
Here $L^*$ acts by precomposition on linear forms and its symmetric
power acts on homogeneous polynomials.
\end{main}
\begin{proof}
Substitution preserves the filtration by order, since $\Phi(0)=0$.
For a homogeneous scalar $H$ of degree $j$ and a constant row $e$,
\[
 \widetilde T(He)\equiv H(LX)eM(0)\pmod{\mathfrak m^{j+1}}
\]
for integral coefficients, hence also on the graded spaces over
$K$. In the basis of row coordinates, right multiplication has
matrix $M(0)^{\mathsf t}$. The product is the characteristic
polynomial by triangularity. The cyclic minimal polynomial divides
it and is integral by the monic argument of
Theorem~\ref{thm:minimal7}.

For every $i$ and $a\ge0$ induction gives
$z_{i+a}=(\widetilde T^a f)(X_i)Y_i$. If the truncation vanishes,
all terms of $P(\widetilde T)f$ have degree at least $k$. Evaluation
gives the claimed order because all $Y_i$ remain integral.
Otherwise take a nonzero coordinate $H$ of the lowest homogeneous
part, of degree $j<k$. A polynomial of degree at most $j$ in each
variable which vanishes on $\{0,\ldots,j\}^n$ is zero. Indeed, fix
all but the last variable, apply the univariate root bound and
repeat on every coefficient. Choose a grid point $u$ with
$H(u)\ne0$ and the corresponding basis column for $Y_0$. At $p^tu$
the leading term has valuation $jt+v(H(u))$, whereas the tail has
valuation at least $(j+1)t$. For $t>v(H(u))$ the estimate fails.
\end{proof}

Thus the single grid $\{0,\ldots,k-1\}^n$ suffices for the converse
as $t$ varies. One path need not suffice. For example, $X_1-X_2$
vanishes at every point of the diagonal. The contraction is only
used to gain precision with $i$. The equivalence at $i=0$ holds
for any integral substitution fixing zero. To recover the scalar
order $a+k$ in Section~\ref{sec:minimal7}, use the row $X^a f$,
truncate at degree $a+k$ and restrict to the invariant subspace
of multiples of $X^a$. Dividing those multiples by $X^a$ gives
exactly the factor $b^a$ in that section.

\subsection{Different digits and observable directions}
Suppose that a finite alphabet indexes pairs $(\Phi_i,M_i)$ as
above. Write $T_i$ for their operators. For a word $w=i_1\cdots i_l$
write $T_w=T_{i_1}\cdots T_{i_l}$, with $T_\varnothing=1$.
Following these steps in chronological order evaluates
$\widetilde T_w f$ on the starting data. For two letters the
matrix appearing on the right of the row is
$M_{i_2}(\Phi_{i_1}(X))M_{i_1}(X)$. This explains the operator order.

Fix a subspace $W\subset K^d$. Let $\pi$ restrict each coefficient
row to $W$ and define
\[
 \mathcal R=\operatorname{span}_K\{T_wf_k\},\qquad
 \mathcal N=\bigcap_w\ker(\pi T_w).
\]
The quotient $\mathcal R/(\mathcal R\cap\mathcal N)$ retains precisely
the distinctions between linear combinations of words that can be
seen after any common prefix, starting with columns in $W\cap O^d$.

\begin{proposition}\label{prop:words8}
For finitely many coefficients $c_w\in O$, the linear combination
of observations after the words $uw$ has order at least $kt$ for
every common prefix $u$, all sufficiently large $t$, and every
starting direction and permitted column, if and only if
$\sum_w c_wT_w f_k\in\mathcal N$. Both spaces above can be computed
using only words of length $\le D-1$.
\end{proposition}
\begin{proof}
For fixed $u$ apply the grid argument of
Theorem~\ref{thm:direction8} to each column of a lattice basis of
$W\cap O^d$. This lattice spans $W$ over $K$, so the condition is
$\pi T_u(\sum_w c_wT_w f_k)=0$. Intersect over $u$. For the length
bound, start with the span of $f_k$ and repeatedly adjoin its current
span's images under all $T_i$. Equality at one step gives stability
at every later step. If nonzero the initial span has dimension one,
leaving at most $D-1$ strict increases. Dually, start with $\ker\pi$
and at each step intersect the current space with all its inverse
images under the $T_i$. Unless $\pi=0$, the initial dimension is at
most $D-1$. If $\pi=0$ the construction is already stationary.
\end{proof}

For a single operator the quotient recovers the cyclic recurrence.
For several operators it tests relations with their order intact.
No assumption that maps for different digits commute is needed.

\newpage
\section{From trinomial moments to a finite test at every offset}
\label{sec:cartier8}
We next give the direct link with the generating function of the
seven trinomial families \cite{Seven,SevenArchive}. It also explains
why a finite-precision calculation can be made before a period
comparison is known.

\subsection{A separate variable for the moments}
For a Laurent polynomial $F$ in $\ell$ variables $x=(x_1,\ldots,x_\ell)$
put $a_j=\operatorname{CT}_x F^j$, where $\operatorname{CT}_x$ takes
the coefficient with every exponent zero. For a polynomial $g$ set
$\theta=y\,d/dy$. Formal expansion at $y=0$ gives
\[
 g(\theta)\operatorname{CT}_x\frac{1}{1-yF}
   =\sum_{j\ge0} g(j)a_j y^j .
\]
In particular, for $F=z\prod_{i=1}^{\ell}(x_i+b_i+c_i/x_i)$,
independence of the $x_i$ gives $a_j=z^j\prod_i T_j(b_i,c_i)$,
where $T_j(b,c)=\operatorname{CT}_x(x+b+c/x)^j$. At $b_i\ne0$
write $c_i/b_i^2=s_i/(1+s_i)^2$ with $1+s_i\ne0$ in a suitable
extension if such a finite choice exists. For each normalized factor substitute
the old variable $x_i=b_i X_i/(1+s_i)$, then rename $X_i$ as
$x_i$. This leaves the constant term unchanged and reduces
$(x_i+b_i+c_i/x_i)/b_i$ to $(1+x_i)(1+s_i/x_i)/(1+s_i)$. Expanding both
binomials and taking matching exponents gives
\[
 a_j y^j=\left(yz\prod_i\frac{b_i}{1+s_i}\right)^j
             \prod_i\sum_{h=0}^j\binom jh^2 s_i^h .
\]
The operation $\theta$ leaves the $s_i$ fixed. Differentiation
along a parametrized curve on which they vary gives additional
terms by the chain rule. This is the reason to keep a separate
moment coordinate until the row has been selected. The original
Laurent expression remains valid even at $b_i=0$.

For N16 the three pairs are $(2,49),(24,294),(24,294)$,
$z=-1/60000$ and $g(j)=140j+39$. N6 uses $(2,1),(16,162),(16,162)$,
$z=1/8800$ and $g(j)=756j+173$, since
$T_j(2,1)=[x^j](1+x)^{2j}=\binom{2j}j$. For either sequence, or
any other sequence $g(j)a_j$, define
\[
 U_r(q)=\sum_{j=qp^r}^{(q+1)p^r-1}g(j)a_j,\qquad
 W_r(m)=\sum_{0\le j<mp^r}g(j)a_j.
\]
For every polynomial $P$ in the forward shift of $r$,
\begin{align*}
 (P(E)U)_r(q)&=(P(E)W)_r(q+1)-(P(E)W)_r(q),\\
 (P(E)W)_r(m)&=\sum_{0\le q<m}(P(E)U)_r(q).
\end{align*}
Thus at any modulus independent of the offset, the two uniform
statements are equivalent. In particular the N16 first-moment
statement of \cite[Theorem A]{SevenCM} uses $P(Z)=Z-p(-3/p)$,
where $(-3/p)$ is the Legendre symbol, and modulus $p^{2r+2}$
in this forward convention, $p\ge11$. Higher differences on
prefixes also give higher differences on blocks. Extra divisibility
in the individual multiplier $m$ need not transfer, since $q,q+1$
are coprime.

\subsection{An integral finite test}
Assume $F\in\Z_p[x_1^{\pm1},\ldots,x_\ell^{\pm1}]$,
$g\in\Z_p[j]$ nonzero and fix $s\ge1$. The following construction
uses the Cartier method of automatic congruences
\cite{RY,StraubCT}. We give the support and the
stopping rule to specify the precise uniformity in $q$ and $r$.
Write $Q=1-yF$, and let $\Delta$ be the convex hull of the
exponents of $Q$, including the $y$-coordinate. Choose any positive
multiple $N$ of $p^{s-1}$ with $N\ge1+\deg g$. Set
\[
 \Delta_x=\operatorname{pr}_x\Delta,\qquad A=\Z/p^s\Z ,
\]
and put
\[
 \mathcal D_N=\{(a,\xi)\in\Z^{1+\ell}:0\le a\le N,\quad
 \xi\in\min(a+1,N)\Delta_x\},\qquad R=\#\mathcal D_N.
\]
Use the free $A$-module $B$ on the monomials in $\mathcal D_N$.
The allowance of one extra copy of $\Delta_x$ at the lower levels
accounts for a digit removed in the $y$ variable alone.
All $y$-exponents are nonnegative. For a digit $i$ let $\Lambda_i$
retain the terms with exponent vector $(i,0,\ldots,0)$ modulo $p$,
subtract that vector and divide the remaining exponents by $p$.
Define
\[
 C_i H=\Lambda_i(HQ^{(p-1)N}),\qquad
 C=\sum_{i=0}^{p-1}C_i,\qquad e(H)=[y^0x^0]H .
\]

\begin{main}[All heights and offsets at one precision]\label{thm:polytope8}
The numerator $H=Q^Ng(\theta)(1/Q)$ belongs to $B$ after reduction,
and each $C_i$ preserves $B$. For any $P\in A[Z]$, the congruence
$(P(E)U)_r(q)=0$ in $A$ for all $q,r\ge0$ is equivalent to
\[
 e\, C_{i_h}\cdots C_{i_1}\, C^r P(C)H=0
 \quad(0\le r<R,\ 0\le h\le sR,\ 0\le i_j<p).
\]
An empty digit list is allowed. In particular $\det(ZI-C)$ gives
a single monic recurrence for every offset at precision $s$.
\end{main}
\begin{proof}
Applying $\theta$ to $J/Q^a$ gives numerator
$Q\theta J-aJ\theta Q$ over $Q^{a+1}$. If the original numerator
has support in $a\Delta$, the new one has support in
$(a+1)\Delta$. Start from $1/Q$ and clear the extra powers to
denominator $Q^N$. An exponent $(a,\xi)$ in $N\Delta$ satisfies
$\xi\in a\Delta_x$ because every nonconstant monomial of $Q$
has $y$-degree one. This proves the assertion for $H$.

Modulo $p$ we have $Q^p\equiv Q(y^p,x^p)$. Raising two polynomials
congruent modulo $p^b$, $b\ge1$, to the $p$th power increases the
precision by at least one, by binomial expansion. Consequently
$Q^{pN}\equiv Q(y^p,x^p)^N\bmod p^s$. Both denominators have
constant term one in $y$. Extraction therefore gives
\[
 \Lambda_i(J/Q^N)=
 \Lambda_i\left(\frac{JQ^{(p-1)N}}{Q(y^p,x^p)^N}\right)
 =\frac{C_iJ}{Q^N}\quad\text{over }A.
\]
For $J\in B$ an exponent $(a,\xi)$ before extraction has
$0\le a\le pN$ and $\xi\in\min(a+1,pN)\Delta_x$. Indeed, if
the two factors contribute $y$-degrees $b$ and $a-b$, their other
coordinates lie in $\min(b+1,N)\Delta_x$ and
$\min(a-b,(p-1)N)\Delta_x$ respectively. Use convexity and
$0\in\Delta_x$. A retained exponent has $a=pa'+i$ and
$\xi=p\xi'$, so $0\le a'\le N$ and
\[
 \xi'\in\min(a'+(i+1)/p,N)\Delta_x
       \subseteq\min(a'+1,N)\Delta_x .
\]
This proves stability, including the case $i=p-1$.

For $J\in B$ let $b_J(q)=[y^qx^0]J/Q^N$. The extraction formula
gives $b_{C_iJ}(q)=b_J(pq+i)$, while $b_J(0)=e(J)$. Summing
over the low $r$ digits gives $U_r(q)=b_{C^rH}(q)$. Reading the
digits $i_1,\ldots,i_h$ of $q$ from least to most significant now
gives the displayed test without the bounds on $r,h$. Extra leading
zeros leave the answer unchanged.

Cayley--Hamilton over $A$ reduces $r$ to $0,\ldots,R-1$. For the
other bound let $L_h$ be the span over $A$ of the rows obtained
from $e$ by at most $h$ digits. Each strict increase has index at
least $p$, and the ambient dual has size $p^{sR}$. Once two
successive spans agree, right multiplication by each $C_i$ preserves
the common span. Hence $L_{sR}$ contains the rows for all offsets.
Testing a generating set of this module suffices. Taking the
characteristic polynomial for $P$ proves the last assertion.
\end{proof}

For the three trinomial factors at N16 and $p\ge11$ we may use
the entire cube $[-1,1]^3$ for $\Delta_x$. At precision one take
$N=2$. The support bound gives $3^3+5^3+5^3=277$ coordinates
before restricting to the generated submodule. To see how much
this can overestimate the actual information, suppose that
$\Delta_x\subseteq[-1,1]^\ell$. For $0\le i<p$ the only exponents
of $F^i$ in $p\Z^\ell$ are zero if present. As
$F^{pj+i}\equiv F(x^p)^j F^i\bmod p$, taking constant terms gives
$a_{pj+i}\equiv a_j a_i\bmod p$. Consequently, for $r\ge1$,
\[
 U_r(q)\equiv a_q
   \left(\sum_{i=0}^{p-1}g(i)a_i\right)
   \left(\sum_{i=0}^{p-1}a_i\right)^{r-1}\pmod p ,
\]
since only the lowest digit enters $g$ modulo $p$. At N16 and
$p=11$ direct expansion of the trinomials gives the residues
$(1,6,4,7,10,0,5,10,6,10,10)$. Their sum is $3$ modulo $11$,
whereas the weighted sum is zero. Thus the two rows already
differ at precision one.

The argument of Theorem~\ref{thm:polytope8} also
works with a continuous weight on $\Z_p$ at fixed precision if
one first splits the indices into residue classes on which the
weight is constant modulo $p^s$. In detail, choose $b$ by uniform
continuity so that agreement modulo $p^b$ suffices. For $r\ge b$
replace $H$ for the unweighted sequence by
\[
 H_b=\sum_{i_1,\ldots,i_b}
    g(i_1+pi_2+\cdots+p^{b-1}i_b)C_{i_b}\cdots C_{i_1}H
\]
and use $C^{r-b}H_b$. Here $g$ takes values in $\Z_p$. For the
finitely many heights $r<b$, split $q$ by its low $b-r$ digits
and sum over the low $r$ digits of the original index. The same
row test then applies to the unrestricted higher digits of $q$,
also for linear combinations involving larger heights, by reading
the same low digits of $q$ in each summand.

This test bounds the work at a given modulus. Its dimension can
grow with $s$, so it does not give a modulus growing with $r$
from one finite computation. A return matrix with an integral
analytic error estimate, or a geometric argument controlling
successive digits, supplies information of a different kind.
The two constructions meet at the row selected by the moment
and the restriction to the columns which can actually occur.

%% file: growing8.tex
\section{Growing precision from the digit expansion}\label{sec:growing8}

The finite test makes no assertion on the growth of its own
state space. With an additional hypothesis on the coefficients,
a different argument gives increasing divisibility for an
arbitrary number of moments and offsets. It compares the moments
projectively, leaving the absolute CM multiplier to geometry.

\subsection{A condition on words}
Write digits from least to most significant. A word $w$ has
length $|w|$ and value $[w]=\sum_i w_i p^i$, starting at zero.
High zero digits are permitted. Suppose $a_n\in\Z_p$, $a_0=1$,
and for each nonempty word there is a number $b(w)$ with
\begin{equation}\label{eq:cuts8}
 b(w)\in p^{|w|-1}\Z_p,\qquad
 a_{[w]}=\sum_{w=w_1\cdots w_j} b(w_1)\cdots b(w_j).
\end{equation}
Sum over all cuts into nonempty contiguous words, with value
one on the empty word. Digitwise products have only singleton
contributions.

For $a_n=\operatorname{CT} F^n$, $F$ Laurent over $\Z_p$, it
suffices that the origin be the only interior lattice point of
the full-dimensional Newton polytope $\Delta_F$. This is the
expansion of Mellit and Vlasenko \cite[Propositions 1--4]{MV}.
We recall it to specify the convention for padded words.
Put $R_0(A)=A$ and for $j\ge1$ put
\[
 R_j(A)=A(x)^{p^j}-A(x^p)^{p^{j-1}} .
\]
The coefficients lie in $p^j\Z_p$ by the binomial argument above,
and the support is in $p^j$ times the Newton polytope of $A$.
Expand the factor at position $i$ as
\[
 (F^{w_i})^{p^i}=\sum_{j_i=0}^i R_{j_i}(F^{w_i})(x^{p^{i-j_i}}).
\]
In a product term mark the interval $[i-j_i,i]$ for every $i$.
Cut at every gap crossed by no interval. On an uncut piece of
length $l$ the sum of the $j_i$ is at least $l-1$, since each
internal gap is covered. The choices on the pieces are independent
after translating the indices to start at zero.

At a cut after $h$ positions, the initial support lies in
$[w_{\rm low}]\Delta_F$ with $[w_{\rm low}]<p^h$ and the other
exponents are multiples of $p^h$. The only intersection with
$p^h\Z^\ell$ is zero, by scaling into the interior of $\Delta_F$.
Thus constant terms multiply across a cut. Take $b(w)$ to be the
sum of the constant terms with no internal cut. This gives
\eqref{eq:cuts8}. A high zero digit forces $j_i=0$ for a nonzero
term. N6 and N16 have the full cube as Newton polytope, so this
applies at primes of integral coefficients.

\subsection{A determinant at unequal heights}
For continuous $g:\Z_p\to\Z_p$ put
\[
 \mathcal W_h(g;m)=\sum_{0\le j<p^h} a_{mp^h+j}g(mp^h+j),\qquad
 B_h=\mathcal W_h(1;0).
\]
For $g_1,\ldots,g_d$ take a common nondecreasing integer modulus
$\omega(t)\ge0$ with $\omega(0)=0$, tending to infinity,
such that $x\equiv y\bmod p^t$ implies
$g_i(x)\equiv g_i(y)\bmod p^{\omega(t)}$. Set
\[
 s(h)=\min_{0\le t\le h}(h-t+\omega(t)).
\]
Then $s(0)=0$, $s(h)\le s(h+1)\le s(h)+1$ and $s(h)\to\infty$,
by $s(h+1)=\min(s(h)+1,\omega(h+1))$. For $1$-Lipschitz
functions one may take $s(h)=h$.

\begin{main}[Mixed heights]\label{thm:mixed8}
Assume \eqref{eq:cuts8}. For heights $h_1\ge\cdots\ge h_d\ge0$
and arbitrary nonnegative offsets $m_1,\ldots,m_d$,
\[
 v_p\!\left(\det\left(\mathcal W_{h_j}(g_i;m_j)\right)_{1\le i,j\le d}\right)
                 \ge\sum_{j=2}^d s(h_j).
\]
At a common height $h$ and for $1$-Lipschitz weights this gives
$(d-1)h$, without any unit assumption.
\end{main}
\begin{proof}
Let $X_h(m)$ be the column of all moments. Fix a word for $m$.
In each partition of the concatenation of the $h$ free digits
and that word, locate the last cut at or before position $h$,
counting the beginning as a cut. Say it is at $h-k$. The
remaining string consists of $k$ free digits followed by the
word for $m$. If $k>0$ the first part of this string has length
at least $k+1$. Its coefficient is divisible by $p^k$. For
$m=0$ one may take the empty word, in which case $k=0$ only.

Sum the suffix weights over the free suffix digits and admissible
partitions, denoting the result by $c_{k,m}\in p^k\Z_p$. Thus
$c_{0,m}=a_m$. The low $h-k$ positions form an arbitrary
partition, independently of the suffix. Replacing the argument
of $g_i$ by its low $h-k$ digits costs $p^{\omega(h-k)}$.
The suffix already supplies $p^k$. Consequently
\begin{equation}\label{eq:topcut8}
 X_h(m)=\sum_{k=0}^h c_{k,m}X_{h-k}(0)+p^{s(h)}E_h(m),
 \qquad E_h(m)\in\Z_p^d .
\end{equation}
The same scalar coefficients work for every row.

Induct on the dimension, and for that dimension on the sum of
the heights. For one row integrality suffices. At total height
zero the bound is also immediate. For a fixed positive total
first consider all offsets zero. If the largest two heights
agree, two columns coincide. Otherwise use the exact identity
\[
 X_{h_1}(0)=\sum_{0\le m<p^{h_1-h_2}} X_{h_2}(m).
\]
The sum of heights decreases, and the required bound is unchanged
since just the largest height decreased to the second. This
proves the zero-offset case before treating arbitrary offsets
at this same total.

Expand each column by \eqref{eq:topcut8}. A term with no error
columns has remaining heights $t_j=h_j-k_j$. Reorder them before
using the zero-offset case. Its valuation is at least
\[
 \sum_j k_j+\sum_j s(t_j)-\max_j s(t_j)
 \ \ge\ \sum_j s(h_j)-s(h_1).
\]
Here $s(t_j)+k_j\ge s(h_j)$ and $t_j\le h_1$. If a nonempty
set of columns is replaced by errors, expand in those columns.
Each contributes at least $s(h_j)$. On the remaining minor
apply induction in dimension with the same modulus and the
same inequality, subtracting at most $s(h_1)$. If every column
is an error the claim follows by integrality.
\end{proof}

The uniform exponent is attained for every odd prime and
$2\le d\le p$. Take $F=-1+p(x+x^{-1})$, so $a_n\equiv(-1)^n\bmod p$.
Use offsets $0,\ldots,d-1$ at height $h$ and weights $1$ and
$p^h\mathbf 1_{ip^h+p^{h+1}\Z_p}$ for $1\le i<d$. They are
$1$-Lipschitz. Each unweighted block sum is a unit, and dividing
the last $d-1$ rows by $p^h$ gives an invertible matrix modulo
$p$. This example allows the weights to depend on the chosen
height. It proves optimality over the stated class.

\subsection{Normalized limits and the nonunit case}
The distinction between a projective comparison and absolute
decay is particularly transparent for the unweighted column.

\begin{corollary}\label{cor:measure8}
If $B_1$ is a unit, there is a bounded $\Z_p$-valued measure
$\mu$ on $\Z_p$ of mass one with
\[
 \mathcal W_h(g;m)\equiv \mathcal W_h(1;m)\int g\,d\mu
                    \pmod {p^{s(h)}}\qquad(m\ge0)
\]
for every continuous $g$, using $1,g$ to define $s$.
If $B_1$ is a nonunit then $B_h\in p^{\lceil h/2\rceil}\Z_p$
and $\mathcal W_h(g;m)\in p^{\lfloor h/2\rfloor}\Z_p$ for every
$1$-Lipschitz $g$ and every $m$.
\end{corollary}
\begin{proof}
Modulo $p$ only singletons in \eqref{eq:cuts8} contribute, so
$B_h\equiv B_1^h$. In the unit case Theorem~\ref{thm:mixed8}
for two rows gives a Cauchy sequence $\mathcal W_h(g;0)/B_h$ with
precision $s(h)$ for every later term. Its limit is linear,
has norm at most one and takes value one at the constant
function one. Evaluating it on indicators of residue balls
gives a bounded finitely additive measure on compact open sets.
Approximation by locally constant functions gives the integral.
Use the two-row assertion again with an arbitrary offset in the
shorter column and pass to the limit in the longer column.

If $B_1$ is a nonunit, sum \eqref{eq:cuts8} over all words of
length $h$ for each fixed list of part lengths. A singleton
supplies a factor $B_1$ and a part of length $j\ge2$ supplies
at least $j-1\ge j/2$ powers of $p$. This proves the first bound.
For $m=0$ expand $g$ on these integers as $g(0)$ plus its
successive increments when the low $b$ digits are retained
instead of the low $b-1$, for $1\le b\le h$. Each increment is
divisible by $p^{b-1}$. Group by the first cut at or after
$b$, say $b+i$, including the terminal cut. The part ending
there has length at least $i+1$, and higher positions contribute
$B_{h-b-i}$. The total valuation is at least
\[
       b-1+i+\lceil(h-b-i)/2\rceil\ge\lfloor h/2\rfloor.
\]
Finally apply \eqref{eq:topcut8} since
$k+\lfloor(h-k)/2\rfloor\ge\lfloor h/2\rfloor$.
\end{proof}

At N16 and $p=11$ we have $B_1\equiv3\bmod11$ and the first
weighted moment has zero integral modulo $11$. For its exact vanishing we can use either the
first-moment congruence of Section~\ref{sec:cartier8} or the
endpoint estimate in \cite[Theorem~A, $k=0$]{CompV}. Indeed write
$u_h=\mathcal W_h(g;0)$. Both give
$u_h=11(-3/11)u_{h-1}+11^{2h}e_h$ with $e_h\in\Z_{11}$.
Starting from $u_0=39$ one obtains $u_h\in11^h\Z_{11}$ by
induction. Since $B_h$ is a unit, $u_h/B_h$ tends to zero. The determinant argument
proves the projective comparison without requiring the CM factor.

%% file: poch13.tex
\section{Rational parameters without a diagonal presentation}\label{s:poch}
Here is another construction of the operator in Section~\ref{sec:words}.
It applies directly to hypergeometric coefficients. For the classical
integrality and formal congruence questions see \cite{DRR,AS}. We use
the valuation of a prefix to choose the lattice. This is important
even when the unscaled transitions contain denominators.

Fix an odd prime $p$. Let $t=(t_1,\ldots,t_d)$ be a list of rational
$p$-integers, none a nonpositive integer. Take integers $e_j$ with
$\sum e_j=0$. Set $(a)_n=\prod_{b=0}^{n-1}(a+b)$, $(a)_0=1$ and
$H_t(n)=\prod_j(t_j)_n^{e_j}$. Include the lower parameter $1$ when
the usual $n!$ occurs. For a digit $i$ in $0,\ldots,p-1$ define
\[
 r_j\equiv-t_j\bmod p,\quad 0\le r_j<p,\qquad
 b_j=(t_j+r_j)/p,\qquad \delta_j=[i>r_j].
\]
The next state is $t'=(b_j+\delta_j)_j$. Its edge has scalar
$K_{ti}=\prod_j(pb_j)^{e_j\delta_j}$ and cost $v(K_{ti})$.
Write $t_0$ for the initial list and $S$ for its reachable states.
In formulas involving components, $t$ denotes the current list.

\begin{theorem}[Rational parameter blocks]\label{th:poch}
The graph is finite. The following conditions are equivalent.
\begin{enumerate}
\item The numbers $v(H_{t_0}(n))$ are bounded below for $n\ge0$.
\item No reachable cycle has negative cost.
\end{enumerate}
When they hold, let $m_t$ be the minimum path cost to $t$, including
the empty path at $t_0$, and put $L=-\min_{t\in S}m_t$. For each $k\ge1$
one monic $A_k$ of degree $s$ gives
\[
 v\left(A_k(E)\sum_{n=qp^h}^{(q+1)p^h-1} g(n)H_{t_0}(n)\right)
 \ge k(h+s)-C_k-L,\qquad q,h\ge0 .
\]
Here $g(a+pX)\in\Z_p\langle X\rangle$ for $0\le a<p$, where brackets
mean power series with coefficients tending to zero. In $C_k,N_k$
use each weight $0,1,2,\ldots$ exactly $p|S|$ times. Then $s\le N_k$.
The polynomial is independent of $g,q$. One may also insert a fixed
integral matrix product on the $h$ low digits with arbitrary integral
initial and terminal vectors. Repeat each weight by the matrix size
and use the corresponding polynomial in that case.
\end{theorem}

\begin{proof}
\emph{Step 1. Removing the multiples of $p$.}
Denominators of the next parameters divide the old denominators,
since the numerator of $t_j+r_j$ in that denominator is divisible
by $p$. The real absolute value of each coordinate at the next step
is at most $|t_j|/p+2$. Iteration bounds every numerator. If the new
parameter were a nonpositive integer, the old one would have been
one as well. Thus the graph is finite and every edge scalar is nonzero.
For $n=px+i$ the factors divisible by $p$ in $(t_j)_n$ have indices
$r_j+pa$, $0\le a<x+\delta_j$. Their product is
$p^x(pb_j)^{\delta_j}(b_j+\delta_j)_x$. Balance cancels all $p^x$,
giving exactly
\[
 H_t(px+i)=K_{ti}U_{ti}(x)H_{t'}(x)
\]
with $U_{ti}(x)$ a product of units to signed powers.

\emph{Step 2. Interpolating the units.}
Put $C=\prod_j\prod_{0\le b<p,\ b\ne r_j}(t_j+b)^{e_j}$.
The nonzero residues have product $-1$, hence $C\equiv1\bmod p$.
Grouping the units by blocks of $p$, their product is
\[
 C^x\prod_j\prod_{\substack{0\le b<i\\ b\ne r_j}}
 (t_j+b+px)^{e_j}
 \prod_j\prod_{\substack{0\le b<p\\ b\ne r_j}}
 \left(\prod_{a=0}^{x-1}(1+pa/(t_j+b))\right)^{e_j}.
\]
The partial factors and their inverses are restricted integral
series by the geometric expansion. For a unit $u$, the logarithm
of the last inner product is interpolated by
\[
 \sum_{\nu\ge1}\frac{(-1)^{\nu+1}p^\nu}{\nu u^\nu}
 \sum_{j=0}^{\nu} \left\{\begin{matrix}\nu\\ j\end{matrix}\right\}
 j!\binom{X}{j+1}.
\]
Indeed the braces are Stirling numbers of the second kind. Expand
$a^\nu$ into falling factorials and sum using Pascal's identity.
Since $j!\binom X{j+1}$ has denominator dividing $j+1$, each outer
term has Gauss valuation at least
$\nu-v_p(\nu)-\lfloor\log_p(\nu+1)\rfloor$.
This tends to infinity and is at least one. For the latter assertion
use $v_p(\nu)\le(\nu-1)/2$ and
$\lfloor\log_p(\nu+1)\rfloor\le\nu/2$ and round up the lower bound.
The exponential converges on $p\Z_p\langle X\rangle$ since
$v_p(j!)\le j/(p-1)$. Apply it also to $X\log C$.
This proves $U_{ti}^{\pm1}\in\Z_p\langle X\rangle$ with the desired
values at all nonnegative integers.

\emph{Step 3. The integral lattice.}
Read a word from the least significant digit, retaining leading
zeros. Iteration with final quotient zero shows that its cost is
exactly $v(H_{t_0}(n))$ because $H_t(0)=1$ in every state.
A negative cycle can be repeated arbitrarily often after a path
to its vertex. Conversely, deleting nonnegative cycles never
increases cost, so shortest paths exist and give a common lower
bound. In particular $m_{t_0}=0$ and $-L$ is the exact global minimum.
For $G_t=p^{m_t}H_t$ the edge multiplier becomes
$V_{ti}=p^{m_t-m_{t'}}K_{ti}U_{ti}$. Its coefficients are integral
by $m_{t'}\le m_t+v(K_{ti})$. Appending the digits of $q$ to a
shortest path to $t$ proves $v(G_t(q))\ge-L$ for every $t,q$.

\emph{Step 4. Direction of transfer.}
Store functions $f_t$ by their series on the $p$ discs $a+p\Z_p$.
This is an integral $c_0$ column. Send it to
\[
 (Tf)_{t'}(x)=\sum_{t,i:\,t\to t'}V_{ti}(x)f_t(px+i).
\]
Initialize $f_{t_0}=g$, all other components zero. For any column
define $\ell_q f=\sum_t p^LG_t(q)f_t(q)$. These rows are bounded
by one. Direct substitution gives
$\ell_q Tf=\sum_{i=0}^{p-1}\ell_{pq+i} f$. Iterating once for each
digit gives precisely the block times $p^L$, including at $h=0$.

\emph{Step 5. Compactness and the rate.}
On the disc $x=a+pX$, the factor $f_t(px+i)$ is its $i$th chart
evaluated at $a+pX$. The coefficient of degree $j$ in a restricted
integral series after that substitution belongs to $p^j\Z_p$ by
the binomial theorem and passage to the limit. This applies also
to $V_{ti}(a+pX)$. Convolution preserves the bound. Thus each
digit operator has the asserted row weights. Apply
Theorem~\ref{th:word} with constant word weight and divide by $p^L$.
The operators act on the starting column from the rightmost factor
first, so the written matrix product reads the high digit first.
Transposing the auxiliary matrices and exchanging the end vectors
gives the opposite convention.
\end{proof}

For clarity, put $D=p|S|$ in the scalar case, and multiply this
number by the auxiliary matrix size in the matrix case. For
$n=Dl+r$, $0\le r<D$, summing the weights gives
\[
 S_n=Dl(l-1)/2+rl,\qquad
 N_k=(2k+1)D,\qquad C_k=Dk(k+1)/2.
\]
Indeed $S_n-kn$ has increments $w_n-k$. Its minimum is reached
after the $Dk$ weights below $k$, and at $n=(2k+1)D$ it is zero
with all further increments positive.

\begin{corollary}[Parameter rescaling]\label{c:scale13}
For fixed $p,k$ the same conclusion holds simultaneously after
multiplying the summand by $\lambda^n$ for any $\lambda\in\Z_p^\times$,
using a common polynomial for these twists. Relative to the
untwisted scalar case one may take $s\le(p-1)N_k$, replacing
$C_k$ by $(p-1)C_k$ and retaining the same $L$.
\end{corollary}
\begin{proof}
Write $\lambda=\zeta u$ with $\zeta^{p-1}=1$ and $u\in1+p\Z_p$.
Absorb $\exp(X\log u)$ into the weight. Since $p\equiv1\bmod p-1$,
the remaining factor is $\zeta^q$ times the product of $\zeta^i$
over the low digits. Take the fixed diagonal matrices
$B_i=\operatorname{diag}_{\xi^{p-1}=1}(\xi^i)$.
Use the coordinate indexed by $\zeta$ at both ends, multiplying
one end by $\zeta^q$. These matrices are independent of the unit
and the offset, so one polynomial works. The size $p-1$ gives
the stated constants by the preceding computation.
\end{proof}

\begin{example}
The parameters $(1/2,1/2,1/2,1,1,1)$ with exponents
$(1,1,1,-1,-1,-1)$ give $\binom{2n}{n}^3/64^n$. Thus $L=0$
at every odd prime. The theorem applies equally at supersingular
parameters. In contrast, $(1)_n/(2)_n=1/(n+1)$ is excluded:
the digit $p-1$ returns $(1,2)$ to itself at cost $-1$.
Consequently balance alone cannot replace the cycle test.
\end{example}
The proof constructs recurrences for the blocks. Identifying a
specific scalar multiplier still requires the cancellation test.
No rational diagonal representation or statement for arbitrary
Picard--Fuchs operators is inferred from this argument.

%% file: Blocks.bbl
\begin{thebibliography}{9}
\bibitem{CompIII} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Analytic primitives, weighted prime dilation and the endpoint of
a hypergeometric sum, companion paper.
\bibitem{CompV} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Exact boundary terms and higher differences of weighted trinomial
sums, companion paper.
\bibitem{CompReg} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Fibre coordinates, a graph model for Frobenius and cyclotomic
evaluations at ramified primes, companion paper.
\bibitem{RY} E. Rowland and R. Yassawi, Automatic congruences for
diagonals of rational functions, \href{https://arxiv.org/abs/1310.8635}{arXiv:1310.8635}.
\bibitem{BV} F. Beukers and M. Vlasenko, Dwork crystals I,
\href{https://arxiv.org/abs/1903.11155}{arXiv:1903.11155}.
\bibitem{Serre} J.-P. Serre, Endomorphismes compl\`etement continus
des espaces de Banach $p$-adiques, \emph{Publ. Math. IHES} \textbf{12} (1962), 69--85.
\bibitem{MV} A. Mellit and M. Vlasenko, Dwork's congruences for the
constant terms of powers of a Laurent polynomial,
\href{https://arxiv.org/abs/1306.5811}{arXiv:1306.5811}.
\bibitem{V} M. Vlasenko, Higher Hasse--Witt matrices,
\href{https://arxiv.org/abs/1605.06440}{arXiv:1605.06440}.
\bibitem{BLS} A. Bostan, P. Lairez and B. Salvy,
Multiple binomial sums, \href{https://arxiv.org/abs/1510.07487}{arXiv:1510.07487}.
\bibitem{Gosper} R.~W. Gosper, Jr., Decision procedure for indefinite
hypergeometric summation, \emph{Proc. Natl. Acad. Sci. USA}
\textbf{75} (1978), 40--42.
\href{https://doi.org/10.1073/pnas.75.1.40}{doi:10.1073/pnas.75.1.40}.
\bibitem{Straub} A. Straub,
\href{https://arminstraub.com/downloads/pub/multivariateapery.pdf}{Multivariate
Ap\'ery numbers and supercongruences of rational functions},
Lemma 5.1, equation (34).
\bibitem{Seven} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c,
Seven lines of trinomial series for $1/\pi$ and their Ramanujan--Sato
evaluations, \href{https://hexagonmath.org/2612.09664v1}{Hexagon 2612.09664v1}.
\bibitem{SevenArchive} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya,
Trinomial K3 surfaces and mirror coordinates, in the Seven Lines
collection, study II, \href{https://doi.org/10.5281/zenodo.25706167}{Zenodo 25706167}.
\bibitem{SevenCM} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c,
Higher supercongruences and CM transfer operators,
\href{https://hexagonmath.org/2612.10032v1}{Hexagon 2612.10032v1}.
\bibitem{StraubCT} A. Straub, On congruence schemes for constant
terms and their applications, \emph{Res. Number Theory} \textbf{8}
(2022), Paper 42, \href{https://arxiv.org/abs/2205.09902}{arXiv:2205.09902}.
\bibitem{DRR} E. Delaygue, T. Rivoal and J. Roques,
On Dwork's $p$-adic formal congruences theorem and hypergeometric mirror maps,
\href{https://arxiv.org/abs/1309.5902}{arXiv:1309.5902}.
\bibitem{AS} A. Adolphson and S. Sperber, On integrality properties
of hypergeometric series,
\href{https://arxiv.org/abs/1905.03235}{arXiv:1905.03235}.
\end{thebibliography}
